\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.06in,headheight=14pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{amsfonts}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\definecolor{pine}{RGB}{17,86,87}
\usepackage[colorlinks,allcolors=pine,pdftitle={Random low-rank matrices can be recovered when most entries are wrong},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathsf T}
\newcommand{\one}{\mathbf 1}
\newcommand{\J}{\mathbf J}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\avg}{\mathbb E}
\newcommand{\B}{\mathbb B}
\newcommand{\tr}{\operatorname{tr}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Random low-rank matrices can be recovered\\[2pt] when most entries are wrong\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small December 28, 2026\\[3pt]Version 1.0.0\quad\href{https://doi.org/10.5281/zenodo.25705304}{doi:10.5281/zenodo.25705304}\\[2pt]First public release and DOI: December 28, 2026 (UTC)\par}
\end{center}
\vspace{6pt}

\begin{abstract}
A random low-rank matrix can be recovered in polynomial time even when all but a fixed fraction $p>0$ of its entries are wrong, the wrong positions are unknown, and the errors are systematic: arbitrary numbers, possibly all of one sign, fixed independently of the matrix. Recovery also tolerates small adversarial noise of size $\eps$. For errors of prescribed sign, the reduction of Cand\`es, Li, Ma and Wright, extended to sampled entries by Chen, Jalali, Sanghavi and Caramanis, needs a clean majority. For a fixed matrix and an unknown error law, recovery with $p\le1/2$ is impossible in general. The randomness that recovery needs can come from the matrix instead of the error signs.

At fixed rank, let the factors of an $N\times N$ matrix be independent with bounded densities on the unit ball, and let each entry read be clean independently with probability $p$. From $(1+\delta)N\log N/p$ readings sampled independently at random, a polynomial-time algorithm achieves root-mean-square error $O(\eps)$. From $(1-\delta)N\log N/p$ such readings, no method can guarantee this, even if the clean positions are disclosed. To first order, hidden errors thus cost no more readings than erasures.

When the rank $r$ grows with $N$, let $M=XY^\T/\sqrt r$ with independent standard Gaussian factors and $r\ge\log^4N$. How many readings are needed? Suppose the errors are bounded by $B\ge1$ and at least a fraction $p$ of each row is clean. With $D$ random readings per row on average, some estimator's error tends to zero as the noise vanishes, uniformly over such errors, if and only if $rB^2/D\to0$. How accurate can recovery be? If every entry is read, the errors are bounded and each entry is independently clean with probability $p$, a polynomial-time algorithm achieves root-mean-square error $O(\eps)$ for $r\le N^c$ and $\eps\le r^{-C}$, where $c,C>0$ depend on $p$. Its key step uses Gaussian integration by parts to tell the matrix from the errors; it works because every row contains many entries with exactly zero error.
\end{abstract}

\section{Introduction}\label{intro}

A low-rank matrix is read entry by entry, and most readings are wrong.
Each wrong reading is off by a gross error, and nothing marks which
readings are clean. How many readings are needed to recover the matrix,
and how accurately? In the experiments of \cite[Section~4.2]{clmw},
Cand\`es, Li, Ma and Wright ask how much is gained by knowing the
locations of the corrupted entries.

Robust principal component analysis answers this when the errors are
random enough. Ganesh et al.\ \cite{ganesh} and Chen, Jalali, Sanghavi
and Caramanis \cite{chen} allow a high density of corruptions when the
signs of the errors are independent and symmetric. For errors of
prescribed sign, Cand\`es, Li, Ma and Wright \cite[Theorem 2.3]{clmw}
remove the errors whose sign disagrees with a random one, which turns
a guarantee for random signs at corruption rate $2q$ into one for
prescribed signs at rate $q$; Chen et al.\ \cite[Lemma 1]{chen} give
the sampled version. This route stops at a clean majority. It cannot be
pushed further for a fixed matrix: Section~\ref{boundaries} shows that
when half or more of the readings are wrong and the error law is
unknown, two different fixed matrices can produce readings with the same
law.

We take the randomness from the matrix instead. The errors are fixed
numbers, chosen independently of a random low-rank matrix; they may all
have the same sign, and a positive fraction $p$ of the readings, possibly
far below one half, is exactly clean. Every reading also carries a
perturbation of size at most $\eps$ that may depend on everything,
including the matrix and the errors. We ask for an error proportional to
$\eps$, or for consistency as $\eps\to0$. Random factors are the
standard test case in this field: Cand\`es and Recht
\cite[Section~7]{cr}, apart from their positive semidefinite examples,
and Cand\`es, Li, Ma and Wright \cite[Section~4.2]{clmw} generate their
test matrices as products of independent Gaussian factors, which is our
growing-rank model up to scaling.

The main finding is that randomness in the matrix can replace randomness
in the errors. Errors of one sign are harder than errors of random sign
because they reinforce one another. In an example in
Section~\ref{boundaries}, every entry is read, every wrong reading carries
the same offset $1/\sqrt r$, and minimizing the sum of absolute residuals
prefers a wrong matrix of the same rank to the true one whenever
$p<0.2044$. Yet when the matrix is random, a clean minority suffices: the
results below allow any fixed $p>0$, with hidden clean positions and with
errors that may be coordinated with one another, though not with the
matrix. Recovery is efficient: the decoders of Theorems~\ref{main}
and~\ref{stable} run in polynomial time, the second at ranks up to a
small power of $N$ when every entry is read. And the costs are sharp: at
fixed rank the number of readings is determined to first order, and at
growing rank the condition $rB^2/D\to0$ is necessary and sufficient for
consistency.

\subsection{Results}

\paragraph{Fixed rank.}
Section~\ref{fixedstart} lets the $2N$ factors be independent in the
unit ball of $\R^r$, with densities bounded by a common constant, and
lets each observed entry be clean independently with probability $p$.
The errors may be unbounded and may depend on which entries are read.
Theorem~\ref{main} shows that $N\log N/p$ readings are the first-order
cost of recovery with root-mean-square error $O(\eps)$ under independent
sampling, and $N\log N/[-\log(1-p)]$ under regular sampling. Above these
counts a polynomial-time decoder succeeds, and for $1/\eps$ at most
polynomial in $N$ a randomized version runs in $N\,\mathrm{polylog}(N)$
operations; below them no estimator can
guarantee such accuracy even when the clean positions are disclosed. To
first order, therefore, hidden errors cost no more readings than
erasures: in this model, knowing the locations of the corrupted entries
saves, to first order, no readings. Theorem~\ref{fixed} replaces random sampling by deterministic
degree and spectral conditions on the observed and clean graphs, and
Corollary~\ref{flag} flags no clean reading and every reading whose gross
error exceeds $2(1+B_N)\eps$, where $B_N=\exp(C\log N/\log\log N)$.

\paragraph{Growing rank.}
Section~\ref{growing} takes Gaussian factors, scaled so that every entry
has variance one, rank $r\ge\log^4 N$, about $D$ readings per row, and
at least $pN$ zero errors in every row. Theorem~\ref{box} shows that
consistency, uniformly over errors bounded by $B\ge1$, is possible exactly
when $rB^2/D\to0$. When $D/r\to\infty$, Theorem~\ref{grow} replaces the
bound $B$ by a condition on the fraction of large errors, with a rate,
and shows that the condition is necessary for classes closed under
reduction and rearrangement. Its converse
uses whole columns of corrupted readings, which the row quota permits;
it does not apply when clean entries are also required in every column.

Theorem~\ref{stable} gives linear stability, not only consistency, when all
entries are read and the clean positions are spread over rows and
columns, for instance a Bernoulli mask of fixed density. For bounded
errors and noise $\eps\le r^{-C}$, a polynomial-time algorithm achieves
root-mean-square error $O(\eps)$ for $\log^4N\le r\le N^c$, where $c$
and $C$ depend on $p$. At zero noise it reaches any prescribed accuracy.

\paragraph{Structured errors.}
Two further results use structure in the errors and need no clean
quota, or a different one. Theorem~\ref{discrete} decodes every observed error exactly when the errors take
values in a known finite set or in a known finite union of translates
of a lattice, with no clean entries at all, provided
$r^2\log^2N=o(\min(D,D^3/N))$ and the noise is at most a small
constant, depending on the set, times $1/r$. Theorem~\ref{modes} treats
errors given by a fixed matrix of rank $o(\sqrt r)$ on a Bernoulli bad
mask, with all entries read. The entries of that matrix have absolute
values in $[a,L]$ with $a>0$, its smallest nonzero singular value is
large, $r=o(\sqrt{N/\log N})$, and the noise satisfies $\eps\le c/r$
with $c$ small. Two singular value truncations then locate the bad
entries exactly, and the matrix is recovered with root-mean-square error
$O(\eps)$, exactly at zero noise.

\subsection{\texorpdfstring{The idea behind Theorem~\ref{stable}}{The idea behind Theorem 4}}

The step most likely to be useful elsewhere is the test in
Section~\ref{stein} that tells a genuine column direction from a
spurious one. Spectral methods applied to the raw readings return the
column space of the matrix together with extra directions created by
the errors. For a candidate subspace $W$ that nearly contains the column
space, the residual of each reading after
projecting its column onto $W$ is a known function of the data. If $W$ contains a
spurious direction $v$, a row's errors are, to high accuracy, a linear
combination of that residual and the coordinate of the data along $v$.
The test is Gaussian integration by parts, weighted by phases of the
residual: genuine directions pass it, and if such a subspace with a
surplus dimension passed every test, the errors of many rows would look
diffuse, in the sense that their weighted characteristic functions are
small. But every row has at least $pN$ zero errors, an atom at zero,
and a Fej\'er average detects it, so some test must fail.
The tests are linear in the candidate direction, so failures can be
accumulated until only the true column space remains; a local Huber fit
then gives the linear error bound. The identity behind the test is the
one used in non-Gaussian component analysis \cite{ngca}; what is new
here is the reason some test must fail, which comes from the clean
entries.

\subsection{Scope}

All results concern random factors and errors fixed independently of
them. The growing-rank results assume Gaussian factors, and their proofs
use Gaussian integration by parts or Gaussian invariance; we do not know
whether these proofs extend to other factor laws. At fixed rank,
Theorem~\ref{main} needs only independent factors in the unit ball with
densities bounded by a common constant, for instance bounded fixed
factors perturbed independently in balls of fixed radius, after
rescaling. Some randomness in the matrix is needed: besides the
fixed-matrix example above, Section~\ref{boundaries} shows that for
$p\le1/2$ randomness in the factors on one side only does not suffice.
The linear stability of Theorem~\ref{stable} requires all entries to be
read, bounded errors and polynomially small noise, and its rank exponent
depends on $p$; Appendix~\ref{sampled}
sketches an extension to sampled entries, which we have not checked and
which no theorem in this paper uses. Section~\ref{boundaries} collects
examples showing which hypotheses cannot simply be dropped, and
Section~\ref{questions} lists open questions.

\medskip
\paragraph{Organization.}
Sections~\ref{growing}--\ref{modes-sec} treat growing rank: the
magnitude criterion, exact decoding of structured errors, linear
stability, and errors of low rank. Sections~\ref{fixedstart}--\ref{necessary}
treat fixed rank, from the model and results through the proofs, and
Section~\ref{boundaries} collects counterexamples for both regimes.
Section~\ref{prior} compares the results with prior work.

\medskip
\noindent\textbf{Conventions.}
Matrices are $N$ by $N$ unless indicated. Write $\J$ for the all-ones
matrix and $\circ$ for entrywise multiplication. Root mean square error
is Frobenius error divided by $N$. The subscript $p$ on a big-$O$ bound
denotes dependence of the constant on a fixed clean fraction.
High probability means probability tending to one as $N\to\infty$.
The algorithms use real arithmetic with the stated rank and
model parameters supplied. We work with the hidden clean mask
through its promised properties only. Spectral calculations and convex
fits are understood in the computational model stated in each result.
We make no claim about bit complexity. The fixed-rank model starts
in Section~\ref{fixedstart} and uses a different normalization.

\section{The magnitude of the errors at growing rank}\label{growing}

Let $X,Y$ be independent $N$ by $r$ standard Gaussian matrices and
$M=XY^\T/\sqrt r$, so each entry has variance one.
Assume $\log^4 N\le r\le N$, $0<D\le N$ and fix $0<p<1$.
On a mask $G$ of independent Bernoulli entries of probability $q=D/N$,
we observe $z_{ij}=M_{ij}+E_{ij}+w_{ij}$. The gross offset array $E$
is fixed before the factors, sample and algorithmic randomness, with
at least $pN$ zeros in each row. The perturbation $w$ can depend on
everything and satisfies $|w_{ij}|\le\eps$ where a known bound
$\eps=o(1)$ is given. Write $\mathcal R=\norm{\widehat M-M}_F/N$.
Consistency means $\mathcal R\to0$ in probability, uniformly in the
allowed fixed offsets and simultaneously in $w$.
The success event may depend on $E$.

\begin{thm}[Magnitude threshold]\label{box}
Let $B=B_N\ge1$. Uniform consistency over $|E_{ij}|\le B$ is
possible if and only if $r B^2/D\to0$.
\end{thm}

For a class $\mathcal E_N$ of arrays satisfying the row quota put
\[
 s=\sqrt{D/r},\qquad
 m=\sup_{E\in\mathcal E_N}\frac1{N^2}\sum_{ij}
                 \min\{1,|E_{ij}|^2/s^2\}.
\]
Thus $m\to0$ means that for every fixed $a>0$ the fraction of
entries larger than $as$ in magnitude tends uniformly to zero.
We call the class closed under reduction and rearrangement if it
contains every array obtainable from a member by permuting its entries,
reducing any magnitudes and choosing any signs, provided the final array
respects the row quota.

\begin{thm}[Tail criterion]\label{grow}
Suppose $D/r\to\infty$. If $m\to0$, a randomized spectral estimator
achieves, with probability tending to one,
\[
 \mathcal R\le C_p/\sqrt{\log\min\{s^2,1/m,1/\eps\}},
\]
where $1/0=\infty$. It suffices to supply the algorithm with an upper
bound on $m$ tending to zero, using that bound in the rate.
The estimator is told $p$, $r$, $D$, $\eps$ and that upper bound on
$m$, and the probability
bound is uniform over the class and simultaneous in $w$.
For classes closed under reduction and rearrangement, $m\to0$
is also necessary: otherwise no estimator, of any complexity, is
uniformly consistent, even at $w=0$.
\end{thm}

For the box, $m\le B^2/s^2$, giving sufficiency in
Theorem~\ref{box}. Even a vanishing fraction of offsets much larger
than $s$ is allowed by Theorem~\ref{grow}. The converse concerns a
whole class, since a particular conspicuously large offset may easily
be recognized. We do not assert optimality of the logarithmic rate.

\subsection{Spectral estimator and proof of sufficiency}
Write $H=\min(s^2,1/m,1/\eps)^{1/64}$, $T=\sqrt{2\log H}$,
$\tau=1/(H\sqrt r)$ and $J=s/H^{16}$. Thus $J\ge H^{16}$.
Clip each observed reading to $[-J,J]$, fill missing entries by zero
and divide by $q$ to form $Z$. Use the \emph{unclipped} readings
in the phase calculation below. Let $P$ be the right singular projector of
$Z$ above $\tau N$. Draw $L=\lceil C_p\log H\rceil$ common frequencies
independently from the density $(1-|t|/T)/T$ on $[-T,T]$.
Ignore $|t|<pT/8$. With $G$ the binary sampling mask and $z$ the
readings, take in each row the first retained $t_i$ satisfying
\[
 u_i(t)=(qN)^{-1}\sum_{j:G_{ij}=1}\exp(\mathrm i t z_{ij}),
 \qquad e^{t^2/2}|u_i(t)|\ge p/4 .
\]
Set $R_{ij}=G_{ij}\operatorname{Im}(\exp(\mathrm i t_i z_{ij})/
u_i(t_i))/(qt_i)$ on observed entries and zero elsewhere, including
rows with no selection. Return $RP$. An optional rank-$r$ truncation
costs at most a factor two in error. This is a polynomial spectral
procedure with elementary functions, without a bit complexity claim.

\begin{proof}
We use operator norm unless indicated. Constants can depend on the fixed $p$.
Here $D/r\to\infty$ implies $r=o(N)$.
With high probability both factor operator norms are at most $2\sqrt N$,
$\sigma_{\min}(X)\ge\sqrt N/2$, and for $b_i=x_i/\sqrt r$ all
$\norm{b_i}^2=1+O(\sqrt{\log N/r})$, likewise on the other side.
These follow from Gaussian concentration. Thus $M$ has row and column
norms $O(\sqrt N)$ and by Gaussian tails maximum entry $O(\sqrt{\log N})$.

\paragraph{Selecting frequencies.}
Let $\phi_i(t)=N^{-1}\sum_j\exp(\mathrm i t E_{ij})$ and
$\mu_i(t)=\exp(-t^2\norm{b_i}^2/2)\phi_i(t)$.
The triangular distribution has nonnegative characteristic function,
a squared sinc. Thus $\avg_t\operatorname{Re}\phi_i(t)\ge p$.
The discarded interval has mass at most $p/4$, leaving probability
at least $p/4$ of a retained draw with real part at least $p/2$.
For large $C_p$ the expected fraction of failures is at most
$H^{-3}$. Markov's inequality gives at most $H^{-2}N$ rows
without such a draw with high probability. Conditional on $X$ and the
list, each row has independent Gaussian projections over columns.
Scalar Bernstein and the bound $|\exp(\mathrm i t w)-1|\le T\eps$
give simultaneously
\[
 |u_i(t)-\mu_i(t)|\le C(\sqrt{\log N/D}+T\eps)=:b .
\]
Here sampled degrees are at most $2D$ with high probability.
Since $T^2\sqrt{\log N/r}=o(1)$ and $H^2 b=o(1/T)$, every row
with a good draw succeeds, and any selected draw satisfies
$|\phi_i|\ge p/8$, $|\mu_i|\ge p/(8H)$. Failed rows cost $O(1/H)$
in normalized Frobenius error by the row bound. Below all estimates
hold before row selection, or uniformly over possible selections.

\paragraph{Two estimates for sampling.}
Write $E_c=\operatorname{clip}_J(E)$ and $Z_0=M+E_c$.
Let $F=\operatorname{clip}_J(M+E)-Z_0$. Each $|F_{ij}|\le |M_{ij}|$
by monotonicity and the Lipschitz bound for clipping. It vanishes
unless $|E_{ij}|>J/2$ or $|M_{ij}|>J/2$. The former set has
fraction at most $4mH^{32}\le4H^{-32}$. Since the mean fourth
moment of $M$ is bounded, its empirical fourth moment is at most
$H^2$ with high probability by Markov. Cauchy--Schwarz on the first
set and the fourth moment bound on the second give
$\norm F_F/N=O(H^{-6})$.

Conditional on the complete matrix, sampling without $w$ contributes
operator error $O(NJ/\sqrt D)$ for $Z_0+F$ and $O(N/\sqrt D)$
for each complete phase matrix. Indeed apply \cite[Corollary 3.12
and Remark 3.13]{bvh} to symmetric dilations before dividing by $q$.
Divide the clipped readings by $J$ for this estimate. The variance
sums are then $O(D)$ and the entry bound times $\sqrt{\log N}$
is $O(\sqrt D)$. Use real and imaginary parts and union
bound over the list. Combining rows of $L$ such errors costs at most
$\sqrt L$ in operator norm by summing squared output norms.

Let $k=\lceil C_0 J^2 H^2r\rceil$ for a sufficiently large fixed constant.
With high probability every real matrix $A$ with $|A_{ij}|\le G_{ij}/q$
has square root sum of its top $k$ squared singular values at most $2N$.
Indeed test against all rank at most $k$ matrices $V$ of Frobenius norm
one. The supremum is bounded by $\sup_V\sum G_{ij}|V_{ij}|/q$.
Its mean part is at most $N$ by Cauchy--Schwarz. The expected supremum
of the absolute centered part is, by symmetrization and the Rademacher
contraction inequality for absolute value, at most
\[
 Cq^{-1}\avg\sup_V|\langle G\circ S,V\rangle|
 \le Cq^{-1}\sqrt{k}\,\avg\norm{G\circ S}
 \le C N\sqrt{k/D}=o(N),
\]
where $S$ has independent fair signs and the last estimate again uses
\cite{bvh}. Markov proves the assertion. Indeed $k/D=O(H^{-30})$.
Since clipping is nonexpansive, the sampled adaptive change in $Z$
splits by singular truncation into a head of Frobenius norm at most
$2N\eps$ and a tail of norm at most $2N\eps/\sqrt k$. Add $F$ to
the head to form $W_1$ and the sampling error to the tail to form
$W_2$. Thus $Z=Z_0+W_1+W_2$, with
\[
 \norm{W_1}_F/N=O(H^{-6}+\eps),\qquad
 \norm{W_2}/N=O(J/\sqrt D+\eps/\sqrt k)=o(\tau).
\]
Since $\norm{Z_0+W_1}_F=O(JN)$ with an absolute constant, fewer
than $k$ singular values exceed $\tau N/2$ for large enough $C_0$.
Thus $\operatorname{rank}P\le k$ by the singular value perturbation bound.

\paragraph{Full phases and capture.}
Let $R_0$ denote the full selected phase ratios using unperturbed
readings and $\mu_i$ in place of $u_i$, zero on failed rows.
After projection the adaptive phase error costs $O(H\eps)$ in
normalized Frobenius norm by the top-$k$ estimate applied directly
to the selected real errors. The sampling term costs
$O(H\sqrt{Lk/D})$ using the operator bound, and replacing denominators
on full phases costs $O(H^2 b)$ entrywise. All are $o(1/T)$.

Put $U=X(X^\T X)^{-1}$. Since
$\avg\norm{X^\T E_c}_F^2=r\norm{E_c}_F^2$, Markov gives
$\norm{U^\T E_c}_F=O(JH\sqrt r)$ with high probability.
Use $M=XU^\T(Z-E_c-W_1-W_2)$, $\norm{Z(I-P)}\le\tau N$ and
$\norm{XU^\T}=1$ to obtain
\[
 \norm{M(I-P)}_F/N
 \le C(\sqrt r\,\tau + JH\sqrt{r/N}+H^{-6}+\eps+\sqrt r\,\norm{W_2}/N)
 =O(1/H).
\]

\paragraph{Projection of the centered residual.}
For each fixed retained $t$ use only rows with $|\phi_i(t)|\ge p/8$,
setting the rest to zero. Define on the valid rows
\[
 \beta_{ij}=\operatorname{Im}(\exp(\mathrm i t E_{ij})/\phi_i(t))/t,
 \qquad \xi_{ij}=R_{0,ij}(t)-\beta_{ij}-M_{ij}.
\]
Conditional on $X$ and the list, the entries of each residual row are
independent, centered and have second moments $O(H^2)$. Moreover
$\sum_j\avg[y_j\xi_{ij}]=0$, since
$\avg[y\exp(\mathrm i t b^\T y)]=\mathrm i t b\exp(-t^2\norm b^2/2)$.
The individual coefficients of $b_i$ in the phase covariance are
$\operatorname{Re}(\exp(\mathrm i t E_{ij})/\phi_i(t))$, averaging
exactly to one. Therefore for a transposed residual row $\xi_i$,
\[
 \avg\norm{E_c\xi_i}^2\lesssim_p H^2\norm{E_c}_F^2,\qquad
 \avg\norm{Y^\T\xi_i}^2\le C N r H^2.
\]
For the second inequality subtract each vector mean, whose sum vanishes,
and use Gaussian fourth moments. Sum over rows and all $L$ choices.
For the selected residual matrix $\Xi$ with failed rows zero, Markov
and the factor norm bounds give with high probability
\[
 \norm{\Xi Z_0^\T}_F\lesssim_p J H^2\sqrt L N^{3/2},\qquad
 \norm{\Xi}_F\le C H^2\sqrt L N .
\]

We also need $\norm{\Xi}\le C H\sqrt L N/\sqrt r$. For a fixed draw,
the bilinear form against fixed unit vectors is centered conditional
on $X$ and the list. It is $C H\norm X/\sqrt r$-Lipschitz in the
Gaussian matrix $Y$ in Frobenius norm. Indeed each column map acts
coordinatewise on $Xy_j/\sqrt r$ with derivatives bounded by $CH$,
and the column coefficients have squared sum one. Gaussian concentration
on two $1/4$-nets of size at most $9^N$ each proves the bound without
$\sqrt L$ for each fixed draw. Combine rows as before.

Finally $\norm{\Xi P}_F\le\norm{\Xi Z^\T}_F/(\tau N)$. Consequently
\[
 \frac{\norm{\Xi P}_F}{N}\le
 \frac{\norm{\Xi Z_0^\T}_F+\norm\Xi\norm{W_1}_F+
       \norm\Xi_F\norm{W_2}}{\tau N^2}
 =o(1/T).
\]
Indeed the three terms are bounded respectively by constants times
$\sqrt L H^3J\sqrt{r/N}$, $\sqrt L H^2(H^{-6}+\eps)$ and
$\sqrt L H^3(J/s+\eps\sqrt{r/k})$. Here $J/s=H^{-16}$ and
$\eps\le H^{-64}$.
The selected bias is bounded entrywise by $64/(p^2T)$.
Combining the three estimates on successful rows and the earlier
failed-row bound proves the result.
\end{proof}
\subsection{Why the scale is necessary}

We give the lower bound with $w=0$. Suppose first that $m$ is bounded
below along a subsequence. Some admissible array then has at least
$cN^2$ entries of magnitude at least $cs$ for a fixed $c>0$.
By reduction and rearrangement we may fill $\lfloor c'N\rfloor$
whole columns with arbitrary numbers in $[-cs,cs]$ for fixed
$0<c'<\min(c,1-p)$, leaving every other entry clean.
For the box converse, on a subsequence with $D/(rB^2)$ bounded,
use instead the whole interval $[-B,B]$ on any fixed fraction of
columns below $1-p$. In either case the available half-width $b$ obeys
$D/b^2=O(r)$.

Choose offsets independently there with density
$b^{-1}\cos^2(\pi t/(2b))$ on $[-b,b]$. This prior is supported on
allowed fixed arrays. Disclose $X$, the corrupted columns and the last
$r-k$ coordinates of every $y_j$, where $k=\min(r,\lfloor N/4\rfloor)$.
After subtracting their known contribution, a corrupted column is
a regression with unknown standard Gaussian $k$-vector $v$ and
design rows $x_{i,1:k}/\sqrt r$ at the sampled locations.
Let $S$ be the gradient in $v$ of the log joint density of $v$
and the observations conditional on design and mask. Integration
by parts gives $\avg\langle\widehat v-v,S\rangle=k$ for any bounded
estimate, including one using all other data. The density vanishes
at the endpoints of the error intervals. The score has mean square
\[
  \avg\norm S^2=k+\frac{\pi^2}{b^2}\frac{Dk}{r}=O(k).
\]
Here the prior contributes $k$, each independent scalar error has
location information $\pi^2/b^2$, and we averaged over the random
design and mask. Hence $\avg\norm{\widehat v-v}^2\ge c_1 k$
by Cauchy--Schwarz.

If a uniformly consistent matrix estimate existed, choose a uniformly
random corrupted column. Its Euclidean error divided by $\sqrt N$
would tend to zero in probability, by averaging truncated squared errors
over the corrupted columns. The first $k$ columns of $X$ have least
singular value at least $c_2\sqrt N$ with high probability by the
Gaussian singular value bound. Least squares on the estimated full
column after subtracting the disclosed contribution thus gives
$\norm{\widehat v-v}/\sqrt k\to0$ in probability, since $r/k=O(1)$.
Project onto the ball of radius $2\sqrt k$. This preserves convergence
and makes the normalized squared errors uniformly integrable by the
Gaussian fourth moment. Their expectations would vanish, contradicting
the score bound. This proves both converses.

\paragraph{Fixed accuracy.}
For fixed $p,B$ and any target $0<\eta<1$, there are constants
$K,\eps_0,N_0$ such that for $N\ge N_0$, $D\ge Kr$ and
$\eps\le\eps_0$ the spectral procedure with these input bounds attains
$\mathcal R\le\eta$ with probability at least $1-\eta$.
Otherwise taking $K,N_0\to\infty$ and $\eps_0\to0$ gives a sequence
contradicting the upper bound. The score proof with $b=B$
also rules out arbitrarily accurate recovery at a bounded ratio $D/r$.
The obstruction uses wholly corrupted columns. It is specific to a
quota on rows alone.

\section{Recovering every offset from a known set}\label{discrete-sec}
Return to the Gaussian product $M=XY^\T/\sqrt r$ with independent
standard normal entries in both factors. A restriction on the possible
values of the offsets can replace the clean quota entirely.

\begin{thm}[Decoding a known set of offsets]\label{discrete}
Let $r\ge\log^4 N$ and $r^2\log^2 N=o(\min(D,D^3/N))$.
On a Bernoulli mask of density $D/N$ the offsets may depend on the
mask independently of the factors. Suppose they lie in a known fixed
finite set or a fixed finite union of translates of a common lattice
in $\R$. For $\eps\le c/r$ with $c>0$ sufficiently small depending
on the set, a polynomial time procedure recovers every observed offset
exactly with probability tending to one, uniformly over adaptive
perturbations bounded by $\eps$. With full observations the resulting
maximum entry error is at most $\eps$. At $\eps=0$ even the unobserved
entries can be recovered exactly with high probability.
\end{thm}

\begin{proof}
Write $\Delta$ for the minimum spacing, excluding the trivial singleton.
Use the lattice period or a period larger than the diameter in the
finite case. Choose a real trigonometric polynomial $h$ with
$(h,h',h'',h''')=(0,1,0,0)$ at each permitted phase. Indeed interpolate
an ordinary complex polynomial at the distinct circle nodes by Hermite
interpolation and take real parts. The change of derivative data under
the exponential map is triangular with nonzero diagonal. Multiply each
frequency-$s$ coefficient by $\exp(s^2/2)$ (angular frequency) to
obtain $g$. Then $\avg g(a+G)=h(a)$ for standard normal $G$.
All derivatives used below are bounded by constants depending on the set.

Average
\[
 r\,g(Z_{i\ell})g(Z_{k\ell})g(Z_{kj})
\]
over observed paths with $k\ne i,\ell\ne j$. Condition on the mask,
offsets and endpoint factors $x_i,y_j$. First omit the perturbations.
Put $t=C\sqrt{\log N/r}$. With high probability all squared factor
norms divided by $r$ differ from one by at most $t$ and
$\max |M_{ij}|=O(\sqrt{\log N})$ by Gaussian tails. Condition only
on typical endpoints. For $u=x_i/\sqrt r,v=x_k/\sqrt r$, the analogous
norm bound for $v$ and $|u^\T v|\le t$ fail with conditional probability
at most $N^{-12}$ for large $C$.

Integrating over $y_\ell$, the first two factors without $r$ have
product mean $u^\T v+O(t^3)$. Indeed, at variance $1+O(t)$ the
means of $g,g',g''$ at any permitted shift are respectively
$O(t^2),1+O(t^2),O(t)$ since differentiating in variance applies
half the second derivative. Taylor expansion in covariance through
order two gives products of the corresponding derivative means divided
by the factorial, with uniform cubic remainder by the finite Fourier
sum. The exceptional tail contributes $O(N^{-6})$ by Cauchy--Schwarz.
Gaussian integration by parts in $x_k$ now gives
\[
 \avg[(u^\T v)g(x_k^\T y_j/\sqrt r+a)]
 = (M_{ij}/r)(1+O(t^2)).
\]
Thus the scaled bias is $O(rt^3+\sqrt{\log N}\,t^2+rN^{-6})=o(1)$.

For each endpoint pair expose the two outer stars first. Their sizes
are of order $D$ uniformly by Chernoff bounds. The independent middle
edges then give $m\asymp D^3/N$ paths and maximum middle degree
$b=O(D^2/N+\log N)$ uniformly by the same bounds and a union bound.
Changing an internal factor of middle degree $d$ changes the average
by at most $Crd/m$. The sum of squared changes is $O(r^2b/m)$ since
the degrees sum to $2m$. Bounded differences and a union bound give
uniform fluctuations $O(r\sqrt{b\log N/m})=o(1)$.

Perturbations cost $O(r\eps)$ by boundedness and Lipschitz continuity.
Subtract the estimate from each observed reading and round to the
nearest permitted value. The total error is below $\Delta/2$ for small
$c$. After subtraction the noiseless case follows by nuclear norm
completion \cite[Theorem 1]{completion}. Indeed Gaussian row norm
and least singular value bounds give coherence $O(1)$ for both spaces
and $D\gg r\log^2 N$. Intersect the completion and decoding events
without conditioning on decoding success.
\end{proof}

\section{Stable recovery for general bounded offsets}\label{stein}
Here we read all entries. The key distinction between
a genuine Gaussian direction and a spurious one appears after conditioning
on a residual. If an extra direction survives our tests, a certain
linear combination of that direction and the residual must look diffuse.
Yet it reproduces a row of offsets, which has an atom at zero.

\begin{thm}[Local stability at growing rank]\label{stable}
Fix $0<p<1$ and $B<\infty$. There exist $c,C>0$ depending on $p$
such that the following holds for $\log^4 N\le r\le N^c$.
Observe $Z=M+E+w$ with $M=XY^\T/\sqrt r$ as in Section~\ref{growing}.
The array $|E_{ij}|\le B$ is fixed independently of $X,Y$.
Its zeros contain a hidden binary mask $H$ with minimum row and column
degrees at least $pN$ and
$\norm{H-\rho\J}_{\op}=o(N/r)$ for some $\rho\in[0,1]$; the mask
enters only the analysis, and we fix it as a function of $E$ before the
factors are drawn.
In particular a Bernoulli clean mask of any fixed density greater
than $p$ suffices with high probability, and $E$ may depend on that mask,
provided the pair is independent of $X,Y$.

For known $0\le\eps\le r^{-C}$ and tolerance $0<\eta<1$ a polynomial
time procedure in the real arithmetic model, using spectral decompositions,
elementary functions and convex programs, achieves
\[
        \norm{\widehat M-M}_F/N\le C_p(\eps+\eta)
\]
with high probability simultaneously for all $|w_{ij}|\le\eps$.
Here the constant depends on $p$ and the number of refinement rounds
is $O(1+\log(1/\eta))$. Take $\eta=\eps$ when $\eps>0$
to obtain a linear error bound.
\end{thm}

The proof gives $C=O(p^{-2})$ and $c=\Omega(p^2)$; we make no claim of
optimality.

There is no lower bound on nonzero offsets and no assumption about their
signs or singular values. The guarantee at zero noise gives arbitrary
precision. The restriction on $\eps$ concerns the radius of stability.
Only the row quota is needed for initialization. The later use of
clean entries in every column is essential to the argument.

\subsection{Finding the Gaussian space}
We use the non-Gaussian component analysis identity of
Blanchard et al.~\cite[Proposition 1 and Eq.~(2)]{ngca}.
See also the spectral methods of Tan and Vershynin~\cite{tvngca}.
Here the columns have different fixed shifts. We must exhibit tests
that detect every surplus subspace despite those shifts.

Put $\alpha=\sqrt{N/r}$, $U=X/\sqrt N$, and let $P$ project onto its
columns. Write $t_j=Z_{:j}/\alpha=Uy_j+d_j+n_j$ where
$d_j=E_{:j}/\alpha$, $n_j=w_{:j}/\alpha$.
Brackets denote empirical averages over columns. Let
$h=N^{-1/4}+\eps$. Constants below can depend on $p,B$.
We use $m$, an even integer depending only on $p$, specified below.
For the crude bounds one may take $b=10m+60$, $C=b+50$ and
$c=1/(8C)$. In particular $r^b h=o(r^{-30})$.

With high probability the row norms of $X,Y$ and all $\norm{t_j}$
are $O(\sqrt r)$. Moreover
\[
 \norm{U^\T U-I}_{\op}+\max_j\norm{U^\T d_j}
       +\norm{\langle d_j y_j^\T\rangle}_F=O(r^2 h).
\]
Use Gaussian tails for the first two terms and the expected squared
Frobenius norm $O(r^2/N)$ for the last. The same sample covariance
estimate holds for $Y$. Thus $Q=\langle tt^\T\rangle$ satisfies
$\norm{(Q-I)U}_F=O(r^5 h)$ by expansion, using
$\max_j\norm{n_j}\le\sqrt r\,\eps$. Let $S$ project onto the eigenvalues
of $Q$ in $[1/2,2]$. Then
\[
 \norm{(I-S)U}_F\le 2\norm{(Q-I)U}_F,\qquad
 \operatorname{rank}S=O(r),\qquad
 \max_i\alpha\norm{S e_i}=O(1).
\]
Indeed use the gap from one outside the window, the trace bound and
$S\preceq2Q$ together with bounded row root mean squares of $Z$.
Nuisance eigenvalues inside the window are allowed.

\paragraph{Linear tests.}
Identify subspaces with their orthogonal projectors. For $W\subseteq S$
form $R_{ij}=Z_{ij}-\alpha e_i^\T Wt_j$.
Take $s_0$ on a geometric grid doubling from $1/(4\sqrt r)$ until
it exceeds $r$, and $\omega=\ell/s_0$, $0\le\ell\le L=L(p)$ integral.
Tests at $-\omega$ are the complex conjugates of those at $\omega$,
so the Fej\'er averages below may use all $|\ell|\le L$.
For $0\le a<m$ let $T_a(t)=t^{\otimes a}$ and define, for $u\in S$,
\[
 D_{i,a,\omega}(W)u=
 \left\langle e^{\mathrm i\omega R_{ij}}
 \left[(u^\T t_j)T_a(t_j)-\partial_u T_a(t_j)
 -\mathrm i\omega\alpha e_i^\T(I-W)u\,T_a(t_j)\right]\right\rangle .
\]
Here $\partial_u$ is the directional derivative. Stack real and imaginary
parts with weight $1/\sqrt N$ to form $D(W)$. This is polynomial size
for fixed $p$, even with explicit tensors. The preceding bounds give
$\norm{D(W)}_{\op}=O(r^{m+4})$.

We claim, simultaneously over $W\subseteq S$,
\begin{equation}\label{stein-pass}
                \norm{D(W)SU}_F=O(r^b h).
\end{equation}
First set $w=0$, take $u=Ue_k$ using the formula on the ambient
space, and replace $\alpha We_i$ throughout by a fixed vector $l$
of bounded norm. Conditional on $X$, integration by parts in $y_{jk}$
cancels the derivatives exactly against the term with $y_{jk}$ in
place of $u^\T t_j$. In particular the derivative of the residual
is $\alpha e_i^\T u-l^\T u$. The discrepancy $u^\T t_j-y_{jk}$
has conditional root mean square $O(r^2h)$, so the mean tensor
has norm $O(r^{m+5}h)$ by Cauchy--Schwarz and Gaussian moments.

Here are details of uniformity in $l$. Truncate columns at
$\norm{y_j}\le 3\sqrt r$, with superpolynomially small tail cost.
Factoring out $l^\T u$ where present, all averages have the form
$\langle H_j e^{-\mathrm i\omega l^\T t_j}\rangle$ with independent
column data and $\norm{H_j}\le C_{m,p,B} r^{m+4}$ in tensor norm.
The coefficient $\alpha e_i^\T u$ is bounded by the factor row bound
even before using $S$. Symmetrize the centered supremum in tensor
norm. Conditional on the columns, for a real coordinate with weights
$h_j$ the expected supremum of the absolute signed sum is at most
\[
 C(1+|\omega|\max_j\norm{t_j})\Big(\sum_j |h_j|^2\Big)^{1/2}.
\]
Indeed subtract the value at zero and use scalar Rademacher contraction
for sine and cosine on the weighted linear forms. Bounded differences
in the signs gives the same bound up to constants in second moment
after squaring. Sum these second moments over coordinates before
taking square roots. Explicitly, the squared norm of the signed
supremum is bounded by the sum of squared coordinate suprema,
and $\sum_{\nu,j}|H_{j,\nu}|^2=\sum_j\norm{H_j}^2$ over tensor
coordinates $\nu$. The resulting expected deviation for the average
is $O(r^{m+6}/\sqrt N)$ independently of tensor dimension. Bounded
differences in the columns now gives $O(r^{m+7}N^{-1/4})$ uniformly
over the indices by a union bound. This reasoning allows data-dependent
$l=\alpha We_i$.

Restoring $w$ changes each tensor by $O(r^{m+8}\eps)$ by telescoping
the tensor products and using the phase Lipschitz bound. Replacing
$U$ by $SU$ in the inputs incurs the preceding projection error times
a polynomial factor. In the only term with an unbounded coordinate
coefficient use
$\sum_i\alpha^2\norm{e_i^\T(I-S)U}^2/N=\norm{(I-S)U}_F^2/r$.
Stacking $O_p(\log r)$ tests per row and summing over $r$ input
columns gives \eqref{stein-pass} with the stated slack.

\paragraph{Why extra dimensions are detectable.}
Suppose $\dim W>r$ and $\norm{(I-W)U}_F\le r^{-20}$. Put
$b_i=\alpha W(I-P)e_i$, $s_i=\norm{b_i}$. Then
\[
 \frac1N\sum_i s_i^2=\frac{\tr(W(I-P))}{r}\ge\frac1r,
 \qquad \max_i s_i=O(1),
\]
where the second bound uses the leverages of $S$ and $P$.
Thus $\Omega(N/r)$ rows have $s_i\ge1/(2\sqrt r)$. The array
\[
 R_{ij}+b_i^\T t_j-E_{ij}
       =w_{ij}+M_{ij}-\alpha e_i^\T PWt_j
\]
has root mean square $O(r^{-20}+r^b h)$ by the bound on $P(I-W)$,
$\norm{t_j}=O(\sqrt r)$ and the bounds on $P d_j,n_j$.
Discard rows where this row root mean square exceeds $r^{-2}$,
losing $o(N/r)$ rows.

For a remaining large row let $v=b_i/s_i\in W$ and choose
$s_0\le s_i<2s_0$. Put $g_j=v^\T t_j$ and $\lambda=s_i/s_0$.
If every unscaled test for this row and scale on $v$ has norm at
most $\kappa$, contraction with $v^{\otimes a}$ gives
\[
 \left|\left\langle e^{\mathrm i\ell R_{ij}/s_0}
       (g_j^{a+1}-a g_j^{a-1})\right\rangle\right|\le\kappa .
\]
The second term is omitted at $a=0$. The residual derivative
vanishes since $v\in W$. By induction the weighted moments through
degree $m$ equal the corresponding moments of a standard Gaussian
$G$ times the average weight, up to $O_m(\kappa)$. Taking $\ell=0$
controls the absolute $m$th moment. Taylor expansion of
$e^{\mathrm i\ell\lambda g_j}$ to degree $m-1$ now yields
\[
 \left|\left\langle
 e^{\mathrm i\ell(R_{ij}/s_0+\lambda g_j)}\right\rangle\right|
 \le e^{-\ell^2/2}+p/8 .
\]
Indeed choose $L$ first, then $m$ even so that
$2(2L)^m\avg|G|^m/m!<p/16$, then $\kappa>0$ sufficiently small.

The nonnegative polynomial
$F(x)=|\sum_{k=0}^L e^{\mathrm ikx}/(L+1)|^2$ has Fourier weights
summing to one, each at most $1/(L+1)$. Choose $L$ so that
$\sum_{\ell\in\mathbb Z} e^{-\ell^2/2}/(L+1)<p/4$.
The average of $F((R_{ij}+s_i g_j)/s_0)$ is then below $p/2$.
But $F(0)=1$ and the zero offsets give a lower bound
$p-O_L(r^{-3/2})$ by the row error and Lipschitz continuity.
This contradiction forces a violation on each retained large row.
Although $v$ varies by row, summing squared Frobenius norms gives
$\norm{D(W)W}_F^2\gtrsim1/r$, hence
$\norm{D(W)W}_{\op}\gtrsim 1/r$.

\paragraph{Accumulating the tests.}
Initialize $A=0$ on $S$. Take $W$ to be the spectral subspace of
$A$ for eigenvalues at most $r^{-4}$. Stop when $\dim W\le r$,
otherwise add $D(W)^\T D(W)$ to $A$ on $S$ and repeat, for at most
$r^2$ updates. If the cap is reached without $\dim W=r$, or if a factor
matrix fitted in the refinement below loses rank, return the zero
matrix; on the event analyzed below neither happens.
Through $r^2$ steps,
$\tr(U^\T SASU)\le O(r^2(r^bh)^2)$ by \eqref{stein-pass}.
Hence $\norm{(I-W)U}_F\le r^{-20}$ by the cutoff and the initial
bound on $S$. In particular $\dim W\ge r$.
At each nonterminal step $\log\det(I+r^4 A)$ increases by at least
$\log(1+c_0r^2)$ for some $c_0>0$. Indeed apply the determinant
identity to the update and use $(I+r^4A)^{-1}\succeq W/2$.
The log determinant is $O(r\log r)$ throughout the first $r^2$ steps
by the rank and norm bounds. Thus the algorithm stops with dimension
$r$. Now $\norm{W-P}_F=O(r^{-20})$ and $WZ$ has root mean squared
error at most $r^{-10}$ by the bounds on $Pd_j,n_j$.

\subsection{Refinement with a hidden clean minority}
The proof uses local quadratic curvature on clean entries and
a fixed clipped score on the others. Huber loss for oblivious
outliers has substantial precedent \cite{dorsi,regob}.

\paragraph{Clean tangent bound.}
Write $L=AY^\T+XD^\T$ with $X^\T A=0$ for an arbitrary tangent
matrix at $M$. With high probability,
\[
              \norm{H\circ L}_F^2\ge\gamma\norm L_F^2
\]
for a constant $\gamma>0$ depending on $p$. Indeed Gaussian sample
covariance concentration on the fixed neighborhoods gives a lower
bound $c_1 pN(\norm A_F^2+\norm D_F^2)$ for the two diagonal squares.
In the cross term the contribution of $\rho\J$ vanishes. Expanding
the two inner products in coordinates and applying Cauchy--Schwarz
bounds the remaining inner product by
\[
 \norm{H-\rho\J}_{\op}
 \left(\sum_i\norm{a_i}^2\norm{x_i}^2
       \sum_j\norm{d'_j}^2\norm{y_j}^2\right)^{1/2}
       =o(N)\norm A_F\norm D_F,
\]
where $d'_j$ denotes row $j$ of $D$. This proves the assertion.
For Bernoulli masks the degree and spectral assumptions follow
by Chernoff bounds and Hoeffding on sphere nets.

\paragraph{Restoring row accuracy.}
Suppose a current estimate has root mean square error at most
$\delta$ with $\eps\le\delta\le r^{-10}$. Take its top $r$ left
singular vectors $V$ as an orthonormal frame. Then
$\norm{(I-VV^\T)X}_{\op}\lesssim\sqrt{Nr}\,\delta$ by best
approximation and the least singular value of $Y$.
Put $T=V^\T X/\sqrt N$, which is well conditioned with singular
values tending to one. Fit every column of $Z$ by absolute regression
on $\sqrt{N/r}V$ with coefficient norm at most $5\sqrt r$.
The ideal design $XT^{-1}/\sqrt r$ has true coefficient $Ty_j$.
Switching designs costs $O(\sqrt r\,\delta)$ in mean absolute loss
uniformly on this ball by the preceding projection bound.

For a displacement $z$ the ideal loss increases by at least
$c_p\norm z/\sqrt r-2\eps$. On the clean neighborhood use the
uniform lower bound for Gaussian absolute projections, obtained
by a sphere net and the sample covariance bound. Elsewhere use
the subgradient $\operatorname{sign}(E_{ij})$, taking zero at zero.
Indeed
$\norm{N^{-1}\sum_i\operatorname{sign}(E_{ij})x_i}=O(\sqrt{r/N})$
simultaneously by Gaussian tails. Consequently every fitted coefficient
differs from $Ty_j$ by $O_p(r\delta)$.
Use these fitted vectors as the next design divided by $\sqrt r$,
regressing each row with the same radius. The ideal coefficients
are $T^{-\T}x_i$, and this design change costs $O_p(r\delta)$
in average absolute loss. The transposed argument gives errors
$O_p(r^{3/2}\delta)$. Undo the two inverse coordinate changes in
the analysis only. Both resulting factors $X',Y'$ have maximum row
errors $O_p(r^2\delta)$, and their product $M'=X'Y'^\T/\sqrt r$
and tangent space $\mathcal T'$ are computable without $T$.

\paragraph{A convex correction.}
The tangent projectors at $M'$ and $M$ differ by $O_p(r^2\delta)$
in Frobenius-induced operator norm, by the factor singular values
and the tangent projection formula. Thus the clean inequality holds
on $\mathcal T'$ with constant $\gamma/2$. The comparison point
\[
 Q_0=M'+[(X-X')Y'^\T+X'(Y-Y')^\T]/\sqrt r
\]
lies in $\mathcal T'$, differs from $M$ entrywise by
$O_p(r^4\delta^2)$ and from $M'$ by at most $r^3\delta$.
Minimize the sum of Huber losses of $Z-Q$ over $Q\in\mathcal T'$
with $\max_{ij}|(Q-M')_{ij}|\le r^3\delta$. Use threshold
$\tau=4r^3\delta$ and derivative equal to clipping at $\pm\tau$.
Clean terms remain quadratic throughout this box. Convexity of
the other terms and comparison with $Q_0$ give, for $\Delta=Q-Q_0$,
\[
 (\gamma/4)\norm\Delta_F^2\le
       \langle\operatorname{clip}_\tau(Z-Q_0),\Delta\rangle .
\]
Replacing the clipped residual by $F=\operatorname{clip}_\tau(E)$
costs at most $N(\eps+O_p(r^4\delta^2))\norm\Delta_F$.
The projection of $F$ onto the true tangent has Frobenius norm
$O(\tau\sqrt{Nr})$ by Gaussian tails on each row of $FY,F^\T X$
and the least singular values of the factors. This holds uniformly
in $\tau$ since $F/\tau$ is affine in $1/\tau$ between consecutive
breakpoints and only $O(N^2)$ endpoints and limits are needed.
Changing tangent projectors costs $O_p(r^2\delta)N\tau$. Thus
\[
 \norm{Q-M}_F/N\le C_p(\eps+r^5\delta^2+r^3\delta\sqrt{r/N})
 \le C_p\eps+\delta/4 .
\]
Start at $r^{-10}$ and halve the bound until it is within a sufficiently
large constant factor of $\max(\eps,\eta)$. Average absolute loss
tolerances $\delta$ and a sufficiently small constant times
$N^2\delta^2$ in summed Huber loss preserve contraction with slack.
These fits are convex programs with quadratic or linear constraints
and standard convex loss representations. This proves
Theorem~\ref{stable}. \hfill$\square$

\section{Continuous offsets with several strong modes}\label{modes-sec}
A different mechanism works for an unknown array of continuously
varying offsets. Here we need a random clean mask. All entries are read.
Write $H$ for an independent Bernoulli clean mask of fixed density
$p\in(0,1)$ and $q=1-p$. Products denoted by $\circ$ are entrywise.

\begin{thm}\label{modes}
Suppose $\log^4 N\le r=o(\sqrt{N/\log N})$ in the Gaussian model.
Let $A$ be any fixed rank $k=o(\sqrt r)$ matrix with
$a\le |A_{ij}|\le L$ and $\sigma_k(A)\ge aN/\sqrt{k}$ for fixed
$0<a<L$. Given
\[
 Z=M+(\J-H)\circ A+w,\qquad |w_{ij}|\le\eps\le c/r,
\]
where $\J$ is all ones, a procedure knowing $k,r,p,a$ identifies $H$
exactly with high probability for small enough $c$, depending on $a,L,p$. After $s$ further
rank truncations its root mean squared error is at most
$C(2^{-s}+\eps)$ with $C$ depending on $p$, simultaneously for all allowed perturbations.
At zero perturbation nuclear norm completion gives exact recovery.
\end{thm}

\begin{proof}
Let $P_d$ denote best rank-$d$ approximation by singular value
truncation. Throughout this section $q$ is the probability of a bad
entry. Our preliminary estimate is
\[
                      P_{r+k}(Z)-P_k(Z).
\]
We show that its entrywise error is less than $a/3$. Write
$W=(p\J-H)\circ A$. Conditional on the factors, $W$ has independent
centered bounded entries. In particular $\norm W_{\op}=O(\sqrt N)$
by the scalar Hoeffding bound on two fixed-radius sphere nets.

Here is the perturbation estimate used twice. Write $Z=T+F$ with
$\operatorname{rank}T=d$, $\sigma_d(T)\gtrsim N/\sqrt d$, and
all rows and columns of $T,F$ of norm $O(\sqrt N)$. Put
$\delta=\norm F_{\op}/N=o(1/\sqrt d)$.
Let $U,V$ be orthonormal bases for the two spaces of $T$.
Suppose rows of $FV,F^\T U$ have norm at most $\beta\sqrt N$.
Then
\[
 \max_{ij}|(P_d(Z)-T)_{ij}|\lesssim \sqrt d\,\beta+d\delta.
\]
Indeed the top singular bases $\widehat U,\widehat V$ of $Z$ have
orthogonal components outside the corresponding true spaces of
operator norm $O(\sqrt d\,\delta)$ by projecting the singular vector
equations and using Weyl's inequality. Thus replacing $V,U$ in the
row bounds costs $O(\sqrt{Nd}\,\delta)$. For $S=Z,T$ form
\[
 (S\widehat V)(\widehat U^\T S\widehat V)^{-1}(\widehat U^\T S).
\]
These products are respectively $P_d(Z)$ and $T$, since both overlaps
with the true bases are invertible. The inverses have norm
$O(\sqrt d/N)$ and differ by $O(d\delta/N)$ by the inverse identity.
Telescoping the three factors gives the assertion.

First take $T=qA$, $F=M+W+w$. Here $\delta=O(1/\sqrt r)$ by
Gaussian singular value bounds. The row and column bounds for $M$
follow from the maximum factor norm $O(\sqrt r)$ and factor
operator norms $O(\sqrt N)$. We may take
$\beta=O(\sqrt{(k+\log N)/N}+\eps)$.
Indeed conditional on $x_i$ each row of $M$ projected onto the
fixed right space is isotropic Gaussian up to scale
$\norm{x_i}/\sqrt r$, and similarly for columns. For $W$ apply
Hoeffding on a half-net of size $5^k$ and union bound over rows
and columns. Thus $P_k(Z)$ estimates $qA$ uniformly to $o(1)$.

Next take $T=M+qA$, $F=W+w$. The concatenation of $X/\sqrt N$
and a fixed orthonormal left basis of $A$ has singular values
$1+o(1)$, since the cross block has norm
$O((\sqrt r+\sqrt k)/\sqrt N)$ by Gaussian invariance. The same
holds on the right. Factoring $T$ through these two concatenations
with middle blocks $(N/\sqrt r)I_r$ and the scaled singular values
of $A$ gives $\sigma_{r+k}(T)\gtrsim N/\sqrt r$.
Now $\delta=O(N^{-1/2}+\eps)$ and
$\beta=O(\sqrt{r/N}+\eps)$ by the same net argument conditional on
the factors. The second truncation therefore costs
$O(r/\sqrt N+r\eps)$ entrywise. This proves the claimed preliminary
accuracy. Threshold the absolute residual at $a/2$ to identify $H$.

For completeness set $\mathcal A S=H\circ S/p$ and
$M_0=P_r(\mathcal A Z)$. Conditional on $M$ with maximum entry
$O(\sqrt{\log N})$, the two-net bound gives
$\norm{(\mathcal A-I)M}_{\op}=O(\sqrt{N\log N})$.
The perturbations contribute at most $N\eps/p$ in operator norm.
Consequently
\[
 \norm{M_0-M}_F=O(\sqrt{rN\log N}+\sqrt r N\eps)
 \le (o(1)+O(c))\,\sigma_r(M).
\]
For the tangent space at $M$ let $P$ be its orthogonal projector.
With high probability $\norm{P(\mathcal A-I)P}_{F\to F}\le1/16$.
Indeed each projected coordinate matrix has squared norm $O(r/N)$
by the two leverage bounds and the tangent projection formula
$PS=P_X S+S P_Y-P_X S P_Y$ with column projectors $P_X,P_Y$.
Their outer products sum to $P$, so matrix Bernstein applies with
summand and variance bounds $O_p(r/N)$, where constants depend on $p$.

Iterate $M_{s+1}=P_r(M_s+\mathcal A(Z-M_s))$.
Write $E,E'$ for consecutive errors, $e,e'$ for their Frobenius
norms and $\sigma=\sigma_r(M)$. Best approximation gives
\[
 (e')^2\le 2\langle E',(I-\mathcal A)E+\mathcal A w\rangle .
\]
First $e'\le C_p(e+N\eps)$. For either error,
$\norm{(I-P)E}_F\le e^2/\sigma$ since the lower right block in
signal coordinates equals the lower left block times the inverse
of the leading block times the upper right block when $e<\sigma/2$
(the inverse has norm at most $2/\sigma$).
Splitting both errors into tangent and normal parts thus gives
\[
 e'\le e/8+C_p(e+e')e/\sigma+2N\eps/p.
\]
For $e/\sigma$ sufficiently small the crude estimate makes the
right side at most $e/2+2N\eps/p$, since $N\eps/\sigma=o(1)$.
Choose $c$ sufficiently small for induction. Exact completion at
zero noise follows as before from \cite{completion}.
\end{proof}

\section{Fixed rank. Model and results}\label{fixedstart}

Write $M_{ij}=x_i^\T y_j$ for $1\le i,j\le N$. All $2N$ factors are
independent in the unit ball $\B^r$ of fixed dimension $r\ge1$. Their
Lebesgue densities may differ and are bounded by a common fixed $K$.
This includes arbitrary bounded deterministic factors perturbed
independently in balls of fixed positive radius, after rescaling.
A bipartite graph $G$ records the observations and $H\subseteq G$ records
the hidden clean edges. On $G$ we receive
\[
     Z_{ij}=M_{ij}+e_{ij}+w_{ij},\qquad
     e|_H=0,\qquad |w_{ij}|\le\eps .
\]
The joint law of $(G,H,e)$ is independent of the factors. In particular,
$e$ may be deterministic given the two graphs. It may be unbounded and
may vanish outside $H$. The perturbations $w$ may depend on everything.
The decoder knows the sampling parameters, $K$, $r$ and a positive tolerance
$\eps$. It sees $G$ and $Z$, with no trusted coordinates or labels.

In both random models below each edge of $G$ belongs to $H$ independently
with fixed probability $0<p<1$. Put $\lambda=-\log(1-p)$ and fix
$0<\delta<1$. All logarithms are natural. In the independent model each
possible edge is sampled independently with probability $D/N$. In the
regular model $G$ is uniform among simple $D$-regular bipartite graphs.
The first-order thresholds are
\[
  \begin{array}{lcc}
    \toprule
    \text{Sampling} & D_* & \text{Number of readings at threshold}\\
    \midrule
    \text{Independent} & \log N/p & N\log N/p\\
    \text{Regular} & \log N/\lambda & N\log N/\lambda\\
    \bottomrule
  \end{array}
\]

\begin{thm}\label{main}
At $D=\lceil(1+\delta)D_*\rceil$ in either model, one can compute
bounded factors with product $\widehat M$ such that
\begin{equation}\label{risk}
  \frac{\norm{\widehat M-M}_F}{N}\le C\eps,\qquad
  \norm{\widehat M-M}_{\max}\le \eps\exp(C\log N/\log\log N).
\end{equation}
For each allowed joint law of graphs and offsets, with probability
$1-o(1)$ the guarantee holds simultaneously for all $\eps>0$ and
all allowed $w$. The failure bound is uniform over laws. The event
itself may depend on the gross offsets. The decoder takes
polynomially many real operations in $N$ and $1+\log^+(1/\eps)$.
Constants may depend on $K,r,p,\delta$.

For $1/\eps$ at most polynomial in $N$, a randomized implementation
uses $N\,\mathrm{polylog}(N)$ operations to return the factors.
On the same success event, for each input fixed before the decoder's
private random bits, the additional failure probability is at most
$N^{-2}$. The proof constants are prohibitive.

At $D\le(1-\delta)D_*$, even with $H$ disclosed, no estimator attains
sufficiently small constant maximum error with probability bounded away
from zero for all allowed offsets. The same holds for normalized
Frobenius error below $c/\sqrt N$. This already holds for uniform factors with $w=0$ and
independent uniform gross offsets on $[1,2]$ outside $H$.
\end{thm}

The lower bound for regular sampling holds for \emph{every} predetermined
graph of the same or smaller total cost. Thus balancing the number of
readings changes the leading constant. The lower bound for mean square
error addresses uniform linear stability. It does not imply impossibility
of consistency in that metric at a fixed noise scale. The upper bound
applies to exact readings at any requested positive accuracy. It gives
neither finite-step symbolic recovery at zero tolerance nor a sharp
maximum-error multiplier. The constants in the construction are large.

\paragraph{Where the assumptions enter.}
Independence of the gross offsets permits a partition chosen before the
factors are drawn. The factors have a density, so a nonzero polynomial
cannot vanish on a positive fraction of their law. The prescribed rank
matters to the proof. With a common offset $a$ on all bad entries,
$M+a\J$ has rank at most $r+1$ and fits all those readings exactly when
$w=0$. Agreement counts without a rank restriction can be misleading.

\section{A deterministic condition on the two graphs}

Write $A,F$ for the biadjacency matrices of $G,H$, respectively, and
$\J=\one\one^\T$. The proof uses only the following conditions, for fixed
positive $c_0,\alpha,L$, with $0<\alpha<1$ and $L\ge1$:
\begin{gather}
 D\ge c_0\log N,\quad D\le N,\quad
 \max_v\deg_G(v)\le LD,\quad \min_v\deg_H(v)\ge\alpha D,
 \label{degrees}\\
 \norm{A/D-\J/N}_{\op}+\norm{F/D-p\J/N}_{\op}
   \le L/\sqrt D. \label{spectral}
\end{gather}
\begin{thm}[Fixed hidden graph]\label{fixed}
For each fixed $(G,H,e)$ satisfying \eqref{degrees}--\eqref{spectral}
and $e|_H=0$, with probability $1-o(1)$ over the factors, the upper
conclusion of Theorem~\ref{main} holds simultaneously for all positive
tolerances and bounded perturbations. The failure bound is uniform over
such triples. The decoder needs only the graph parameters
$c_0,\alpha,L,D$, a positive lower bound on $p$, and $r,K$ in addition
to the readings, observation locations and tolerance. Here constants
depend on $K,r,c_0,\alpha,L$ and that lower bound in place of
the random sampling parameters.
\end{thm}
The algorithm uses the lower bound on $p$ only to control the transfer
of clean product discrepancies in Section~\ref{refine}. In random
sampling one still needs appropriate degree bounds or sufficient
information to choose them. A conservative design can use a guaranteed
lower bound on the clean probability throughout.

\begin{cor}[Locating gross errors]\label{flag}
Let $B_N=\exp(C\log N/\log\log N)$ be the maximum-error multiplier in
\eqref{risk}. Flag an observed edge if
$|Z_{ij}-\widehat M_{ij}|>(1+B_N)\eps$.
On the same event no edge with zero gross offset is flagged and all
edges with $|e_{ij}|>2(1+B_N)\eps$ are flagged.
\end{cor}
This follows by two triangle inequalities. Arbitrarily small gross
offsets need not be detectable. For an arithmetic implementation one
may use the multiplier $\max\{1/c_*,4S A_*^\ell/c_*\}$ from the tail
bound below, using $1/c_*$ alone on the large-tolerance branch.

\paragraph{Verification for random sampling.}

In independent sampling the clean degree has law
$\mathrm{Bin}(N,pD/N)$. Its lower tail at $\alpha D$ is bounded by
$\exp[-D(p-\alpha+\alpha\log(\alpha/p))]$ for $\alpha<p$.
In regular sampling the exponent is $D\,\mathrm{KL}(\alpha\|p)$, where
$\mathrm{KL}$ denotes binary relative entropy. The rate constants tend
to $p$ and $\lambda$, respectively, as $\alpha\downarrow0$. Take
$\alpha$ small enough to union bound over $2N$ vertices. Upper degrees
follow by the usual upper tail or regularity.

For independent sampling, apply the bounded-entry norm bound
of Bandeira and van Handel \cite[Corollary 3.12 and Remark 3.13]{bvh}
to the symmetric dilations of $A-\avg A$ and $F-\avg F$.
The largest row variance sum is $O(D)$, the entry bound is one, and
$\sqrt{\log N}=O(\sqrt D)$. For regular sampling use
Zhu \cite[Theorem 1.1]{zhu} for $A$ and apply the same bounded-entry
estimate to $F-pA$ conditional on $A$. These give \eqref{spectral}
with probability tending to one.

We use the following consequence repeatedly. If a set of $bN$ vertices
on one side has $b<c/2$, the fraction on the opposite side having at
least $cD$ neighbors in that set is at most
\begin{equation}\label{expand}
       \frac{4L^2 b}{c^2 D}.
\end{equation}
Indeed, apply $A/D-\J/N$ or its transpose to the indicator. The conclusion
is simultaneous for all sets, even ones chosen using the observations.

\section{A local fit with imperfect neighbors}\label{local}

A frame is an invertible $r$ by $r$ matrix $T$. The corresponding true
factors are $Tx_i$ and $T^{-\T}y_j$, and their products do not change.
Say the frame is bounded by $R$ if both operator norms are at most $R$.
In this section fix $R\ge1$. All constants may depend on this bound.

\begin{lem}\label{locallemma}
There is a constant $c\in(0,\alpha/8)$ and a simultaneous event of
probability $1-o(1)$ with the following property. Take any frame bounded
by $R$, and any estimates at the neighbors of a vertex. Let $q$ be the
$\lceil cD\rceil$-th largest Euclidean error of these estimates relative
to the frame. A local fit in the ball of radius $R+1$ has error at most
$C_0(\eps+q)$ in the same frame. The procedure uses only readings and
neighbor estimates and works on either side.
\end{lem}

\begin{proof}
Fix a row and condition on the graphs and offsets. We need two events
for its true column neighbors. For every fixed $s>0$ small enough, every
subset of at least $sD$ of these neighbors contains $r$ vectors with
least singular value bounded below by a constant. Indeed, a slab
$|v^\T y|\le t$ with unit normal has probability at most $C_Kt$,
uniformly. Cover unit normals by a $t$-net, double the width and union
bound over at most $2^{LD}$ subsets. The probability of failure is at
most $C_t 2^{LD}(2C_Kt)^{sD}$. If no such slab contains the subset,
choose one point at a time away from the span of the previous ones.
The successive distances lower bound the determinant, while all norms
are bounded. Take $s=\alpha/8$.

Second, simultaneously for every $z\in\R^r$ and $u\ge0$,
\begin{equation}\label{refit}
 \#\{j\sim i: |z^\T y_j-e_{ij}|\le u\}\ge sD
       \quad\Longrightarrow\quad \norm z\le C_1 u.
\end{equation}
For a proposed witnessing subset take $E$ the maximum absolute offset
there, put $a_j=e_{ij}/E$ (zero if $E=0$), and suppose
$\norm z>C_1u$. Then for $v=z/\norm z$ and $t=E/\norm z\le2$,
all $|v^\T y_j-ta_j|\le1/C_1$. A fixed $1/C_1$-net of the unit sphere
and $[0,2]$ increases this tolerance to at most $3/C_1$.
The same slab bound, now with arbitrary centers, gives failure at most
$C_{C_1}2^{LD}(3C_K/C_1)^{sD}$. Both rates can beat $\exp(-aD)$
for any prescribed $a$, by taking the width small and $C_1$ large.
Since $D\ge c_0\log N$, union bound over both sides. This gives an event
before the choice of estimates, frames, precision or perturbations.

Compute the fit by enumerating $r$ neighboring estimates at a time,
solving their linear equations when nonsingular, projecting the solution
onto the ball of radius $R+1$, and including zero. Minimize the
$\lceil\alpha D/2\rceil$-th smallest absolute residual over this list.
Fewer than $cD$ neighbors have error strictly above $q$. For small
$\eps+q$, the first event gives a well-conditioned clean tuple among
the others, also after the change of frame and perturbation. Its solution
has error $O(\eps+q)$ by the inverse bound, hence residual $O(\eps+q)$
on every such clean edge. The winner therefore has this residual on
at least $\lceil\alpha D/2\rceil$ edges. After removing poor references
at least $sD$ remain. Replacing estimates by true framed factors and
removing $w$ costs $O(\eps+q)$ because the winner is bounded.
Apply \eqref{refit} with $z=T^{-1}\widehat x_i-x_i$ for this candidate
$\widehat x_i$. Large $\eps+q$ is covered by boundedness. The column
proof exchanges the roles of the two sides.
\end{proof}

We will apply this lemma synchronously, using the previous estimates
on both sides. If at most a fraction $b<c/2$ on each side have error
above $h\ge\eps$, \eqref{expand} shows that all but $O(bN/D)$ centers
per side have error at most $2C_0h$. This observation is what allows
the number of exceptional vertices to remain controlled during refinement.

\section{Compression of scores on a sparse graph}\label{compression}

Write $P=A/D$. We use a simple spectral form of sparse regularity.
Similar cut approximation and optimization results are developed in
\cite{ccf}. We include an argument for this particular hypothesis.

\begin{lem}\label{compress}
Given fixed $k$ and $\eta>0$, suppose $|W_\ell|\le P$ entrywise for
$1\le\ell\le k$. There are common row and column partitions into at
most a constant number of cells, independent of $N$, such that for
each matrix its block averages $\overline W_\ell$ satisfy
\[
       \norm{W_\ell-\overline W_\ell}_{\op}\le\eta .
\]
The partitions can be obtained in polynomially many real operations.
\end{lem}

\begin{proof}
We give an elementary construction avoiding exact eigenvalue
computations. Consider one matrix $W$. We have
$\norm W_{\op}\le\norm P_{\op}\le2$ for large $N$. Let $0<t<1$
be a small fixed multiple of $\min(\eta,1)$. Build orthonormal
left directions with projector $Q$, initially zero. Form $B=(I-Q)W$.
If $\norm B_{\op}>t$, one can find a unit vector $v$ with
$\norm{Bv}>t/2$ as follows. Normalize each nonzero
$(B^\T B)^m e_i$ for standard basis vectors $e_i$, with
$m=\lceil 2\log_2(2N)\rceil$. Some $e_i$ has component at least
$1/\sqrt N$ in a top right singular direction. Relative to this
component the part with singular values below $\norm B_{\op}/\sqrt2$
then has norm at most $\sqrt N\,2^{-m}$. Thus a successful vector is
found whenever the norm exceeds $t$. If none is found, stop. Otherwise
adjoin $u=Bv/\norm{Bv}$ to the left directions. Apply the same procedure
to $W^\T$ for right directions.

Here is why the number of steps is bounded. For every unit vector $v$,
\[
 |Wv|\le P|v|\le \one/\sqrt N + \big|(P-\J/N)\,|v|\big|,
\]
where the last term means the coordinatewise modulus of
$(P-\J/N)$ applied to the vector $|v|$, taken after multiplication.
It has Euclidean norm $o(1)$. Thus $Wv$ is within $o(1)$ in Euclidean
norm of a vector bounded entrywise by $1/\sqrt N$. By induction, for
any fixed number $l$ of steps, every selected $u_i$ is within $o(1)$
of a vector bounded by $C_{l,t}/\sqrt N$: subtract the previous
directions with coefficients at most two and divide by at least $t/2$.
This reasoning also applies to $W^\T u_i$ without the induction.

If $l$ steps occur, clip and quantize all these $u_i,W^\T u_i$ to a
fine fixed mesh divided by $\sqrt N$, and group coordinates by their
quantized values. With $U,V$ the projections onto the respective
cell-constant subspaces, $\norm{VW^\T Uu_i}\ge t/4$, since
$\norm{W^\T u_i}\ge u_i^\T Wv_i>t/2$. But
\[
  l t^2/16\le \norm{UWV}_F^2\le\norm{UPV}_F^2\le(1+o(1))^2 .
\]
The first inequality uses orthonormality, the second uses domination
of block averages, and the last uses \eqref{spectral} on fixed-rank
subspaces. Taking $l>32/t^2$ gives a contradiction. The numbers of
cells here may depend on $l,t$, both fixed before $N$ grows.

Finally quantize the bounded lists of left and right directions from
all $k$ matrices to common partitions. Their projections $U,V$ preserve
each direction to any fixed accuracy for large $N$. For each matrix,
$\norm{(I-U)W}_{\op}\le t+2\norm{(I-U)Q}_{\op}\le 2t$
by choosing this accuracy sufficiently small. The analogous right bound
gives $\norm{W-UWV}_{\op}\le4t$. Block averaging is $UWV$.
Clipping and rounding use comparisons against fixed grids after
rescaling by $\sqrt N$. Integer loop bounds involving logarithms
can be set by repeated doubling.
\end{proof}

\begin{cor}\label{opt}
With at most $k$ labels per vertex and arbitrary scores in $[0,1]$
depending on an edge and its two endpoint labels, total score can be
maximized to additive $\xi ND$ in polynomial time for fixed $k,\xi>0$.
\end{cor}

\begin{proof}
Pad each list by repeated labels. For each ordered label pair divide its
score matrix by $D$, using zero on nonedges. Apply Lemma~\ref{compress}
with $\eta<\xi/(2k^2)$. The change of any normalized score is at most
$k^2\eta N$, by testing the matrices on indicator vectors.
For block averages the score depends only on label counts in each cell.
Enumerate these counts and realize the maximizing counts in any order.
If there are at most $m_0$ cells per side, this takes at most
$(N+1)^{2k m_0}$ count arrays. The constants are independent of precision.

For score optimization the polynomial exponent can be taken
independent of the parameters. Use $\eta<\xi/(4k^2)$, and in each cell of size $n'$ round
down the first $k-1$ counts to multiples of
$\max(1,\lfloor\gamma n'\rfloor)$, assigning the remainder to the last
label. This gives a constant number of count choices per cell. There
is a rounding of an optimum changing at most $k\gamma N$ vertices per
side, since a step of one changes nothing. Its original score loss is
at most $2Lk\gamma ND$ by maximum degree. Take $\gamma<\xi/(4Lk)$
and apply the two compression error bounds as before. Thus one
compression takes $O(N^2 D\log N)$ operations, by applying each power
to each basis vector separately, using sparse matrix products and
fixed-rank projections. The local tuple search costs $O(N D^{r+2})$
per round including residual sorting, or less. All constants can still
be prohibitively large.
\end{proof}

\section{An obstruction to fitting many large offsets}\label{nogain}

This is the part that uses randomness of the factors beyond the local
conditioning estimates. We compare candidates at distance $O(h)$ with
gross errors at the same scale. A dyadic scale means $h=2^{-m}$ for
an integer $m\ge0$.

\begin{lem}\label{gain}
Fix $B,a,\zeta>0$. There exists $\theta>0$ such that with probability
$1-o(1)$, simultaneously for all dyadic scales $h$ and \emph{all}
vectors $u_i,v_j$ of norm at most $B$, fewer than $\zeta ND$ edges of
$G$ satisfy both
\begin{align}
 |e_{ij}|&\ge ah, \nonumber\\
 |(x_i+h u_i)^\T(y_j+h v_j)-x_i^\T y_j-e_{ij}|&\le \theta h.
 \label{fit}
\end{align}
The displacements may depend on every factor and observation.
\end{lem}

\begin{proof}
We can take $\zeta<1$ and $\theta<1$. Put $B'=2B+B^2+1$. Only
$ah\le|e_{ij}|\le B'h$ contributes. The case $a>B'$ is immediate.
A nonzero offset belongs to at most $2+\log_2(B'/a)$ such bands.
Since there are at most $LND$ edges, only a constant number of scales
can have at least $\zeta ND$ edges in their bands. They are determined
before the factors are drawn.

\paragraph{A small square.}
Put $s=r+1$. For real $s$ by $r$ matrices $X,Y$ with rows in the
unit ball and a real $s$ by $s$ matrix $E$, let
\[
       f_{h,E}(X,Y)=h^{-1}\det(XY^\T+hE).
\]
It is polynomial, including at $h=0$ by cancellation of the constant
term in $h$. Its part of degree $2r$ in the factors is
\[
     \sum_{i,j=1}^s (-1)^{i+j}E_{ij}
          \det X_{\widehat i}\det Y_{\widehat j},
\]
where a hat deletes a row. These products are linearly independent since
their multidegrees in the row variables distinguish the omitted pair.
Thus $f_{h,E}$ is nonzero as a polynomial whenever $E\ne0$.
For independent factor rows with any densities bounded by $K$,
\begin{equation}\label{det}
 \sup_{0\le h\le1,\ a\le|E_{ij}|\le B'}
       \Pr\{|f_{h,E}(X,Y)|\le t\}\longrightarrow0
       \quad(t\downarrow0),
\end{equation}
uniformly in the row laws. Indeed bound by $K^{2s}$ times Lebesgue
volume on the product of balls. Any converging parameter subsequence
has a nonzero limit polynomial with null zero set, so dominated
convergence applies. If $XY^\T+hE$ lies entrywise within $3\theta h$
of a rank at most $r$ matrix, the absolute polynomial value is at most
$C_2\theta$ by the determinant expansion on bounded entries.
Choose $\theta$ so that \eqref{det} at $C_2\theta$ is below
$(\zeta/2)^{s^2}$. We next show why this square is relevant even when
there are no such squares in the observation graph.

\paragraph{Compression before exposure.}
Fix one of the relevant scales. Color band edges by rounding $e_{ij}/h$
to a finite mesh in $[-B',-a]\cup[a,B']$, with centers in this set.
Give all other edges a null color. Use finite meshes also for a true
factor and a displacement, with representatives in their respective
balls. Make these meshes so fine that replacing all arguments in
\[
             u^\T y+x^\T v+h u^\T v-e_{ij}/h
\]
by their representatives changes the expression by at most $\theta$.
Use Lemma~\ref{compress} on every color adjacency divided by $D$,
including the null color. The resulting partitions depend only on the
graphs, offsets and scale. For any assignment of factor and displacement
bins to the vertices, the number of non-null edges passing the binned
test at tolerance $2\theta$, divided by $ND$, changes by at most
$\zeta/8$ upon block averaging. Indeed each color and pair of endpoint
labels contributes a rectangle sum, with normalized change at most
$\eta$. Choose $\eta$ smaller than $\zeta/8$ divided by the fixed
number of such terms.

\paragraph{A dense experiment.}
Discard cells of size less than $\rho N$ on each side. With the number
of cells fixed, take $\rho$ so small that deleted incident edges cost
at most $\zeta ND/8$ by \eqref{degrees}. For retained cells $I,J$ let
$n_{IJ}$ be their edge count. By \eqref{spectral},
\[
     n_{IJ}/(ND)= (|I|/N)(|J|/N)+o(1)
\]
uniformly for these cells, and $n_{IJ}>0$ for large $N$. In either
partition, the empirical true-factor bin frequencies in each retained
cell differ in total variation by $o(1)$ from those of the mixture
of its vertex laws with equal weights, with probability $1-o(1)$.
This follows by bounded independent concentration for the fixed
bins and cells, before choosing any displacements. Union bound over
the bounded number of relevant scales.

On this event suppose the conclusion fails for some displacements.
Draw a row cell and a column cell independently by their sizes divided
by $N$, declaring a failed test for any discarded cell. In each retained
cell draw a new factor from its mixture law and choose a displacement
bin according to the empirical conditional frequencies in the cell
given the factor bin. Use any rule on empty bins. Independently of
these draws given the cells, choose the edge color with probabilities
$n_{IJ,\ell}/n_{IJ}$, the observed proportions of the colors between
the cells. The empirical frequencies in this experiment are fixed
parameters once the original sample and the proposed displacements are
fixed.

The binned test succeeds with probability at least
$\zeta-\zeta/8-\zeta/8-o(1)\ge\zeta/2$. To see this directly, the
block-averaged contribution of a retained rectangle is its mass
$n_{IJ}/(ND)$ times the expectation of the test under independent
empirical endpoint labels and its color proportions. Replacing its mass
by the product of cell probabilities and the endpoint laws by the
mixture-bin construction costs $o(1)$ in total. A successful binned
test implies the unbinned inequality at tolerance $3\theta$ for the
fresh factors with the chosen displacement representatives and color
center.

\paragraph{Amplification and contradiction.}
Draw $s$ independent endpoints on each side and a fresh color for each
crossing, independently conditional on the cells. If $g(U,V)$ is the
conditional success probability given the two endpoint records, then
\[
 \Pr(\text{all succeed})
 =\avg_{U_1,\ldots,U_s}\left(\avg_V\prod_i g(U_i,V)\right)^s
 \ \ge\ \left(\avg_V(\avg_U g(U,V))^s\right)^s
 \ \ge\ (\zeta/2)^{s^2}.
\]
Condition now \emph{only} on the cells and colors. If a cell was
discarded or a color is null, simultaneous success is impossible.
Otherwise the fresh true rows are independent with densities bounded
by $K$, and the matrix $E$ of centers is fixed. Simultaneous success
places $XY^\T+hE$ within $3\theta h$ of the rank at most $r$ product
of the displaced factors. By \eqref{det} this has probability strictly
less than $(\zeta/2)^{s^2}$, a contradiction. No conditioning on
displacement labels or the success event is involved in this last bound.
\end{proof}

The constants chosen by compactness are fixed for a given model.
They can also be bounded by finite searches if desired. For example,
in \eqref{det} cover the compact parameter boxes and factor domain
by successively finer grids. Use a uniform derivative bound on the
polynomial to count all factor boxes that may meet a given sublevel set
for a parameter box. Shrinking the level and the grid size makes the
largest such volume tend to zero by the same subsequence argument.
This gives a finite stopping test for any prescribed positive bound.

\section{One refinement step}\label{refine}

Use row notation $X,Y$ for the factor matrices. On a single event of
probability tending to one, the least singular values of both are
at least $2\sigma\sqrt N$ for fixed $0<\sigma<1/4$. In fact the slab
bound from Lemma~\ref{locallemma} bounds all directional second moments
below, and the entries of the empirical second moment matrices concentrate
by independence. Removing $o(N)$ rows leaves least singular values at
least $\sigma\sqrt N$, uniformly by the row norm bound.

\paragraph{The invariant.}
Take $R=4/\sigma$, $S=R+1$. Use Lemma~\ref{locallemma} with this $R$,
and fix $0<b<c/2$. After each step at scale $h$ the output vectors
have norm at most $S$. In some frame bounded by $R$, all but $bN$
vectors per side have error at most $h/2$. We also need the following
stronger assertion. At any step whose input already has errors at most
$h$ outside $bN$ exceptions on each side in such a frame, every vertex
satisfies
\begin{equation}\label{recursion}
      d_{\rm new}\le C_3(h+q_{\rm old}),
\end{equation}
where $d_{\rm new}$ is its error in the new frame and $q_{\rm old}$ is
the neighbor statistic in Lemma~\ref{locallemma} in the old frame.
All constants are independent of the round. A step requires
$\eps\le c_* h$ for a fixed small $c_*>0$.

\paragraph{Centers and candidates.}
For initialization at $h=1$ take all centers zero and use the identity
as old frame. In subsequent steps form the local fits. By
\eqref{expand} and Lemma~\ref{locallemma}, on sets $I,J$ of all but
$O(N/D)$ vertices per side the centers lie within $C_4 h$ of the old
framed truth, with $C_4=\max(1,2C_0)$. The sets are used for the proof
only. At each center allow a fixed fine mesh of shifts of norm at most
$(C_4+1)h$, followed by projection onto the ball of radius $S$.
The resulting labels include a choice approximating the framed truth
on $I,J$ to within $\nu h$, for a fixed mesh accuracy $\nu>0$.
Every candidate on $I,J$ is within $(2C_4+1)h$ of the old framed truth.
Undoing the frame, its displacement there is at most $Bh$ for
$B=R(2C_4+1)$. Assign zero displacements off $I,J$ when using
Lemma~\ref{gain}.

\paragraph{Scoring rule.}
Choose a small loss tolerance $\zeta>0$ and a large fixed integer $m$.
Take $a_1\le1$ and recursively choose
\[
      0<\theta_j<a_j/4,\qquad 0<a_{j+1}<\theta_j/2,
\]
with Lemma~\ref{gain} valid at tolerance $2\theta_j$ and parameters
$B,a_j,\zeta$. We may decrease $\theta_1$ further before choosing
$a_2$. Choose $\nu,c_*$ small enough that $2S\nu+c_*\le\theta_m/2$
and $c_*\le1$. Give a candidate pair $\tilde x_i,\tilde y_j$ score
\[
   m^{-1}\sum_{l=1}^m
       \one\{|\tilde x_i^\T\tilde y_j-Z_{ij}|\le\theta_l h\}
\]
on the edge. Apply Corollary~\ref{opt} with $\xi=\zeta$. Denote the
selected row matrices, before normalization, by $U,V$.

Consider the competing labels within $\nu h$ of the framed truth
on $I,J$. At level $l$ they fit every edge there with
$|e_{ij}|\le\theta_l h/2$. Our selected labels can gain over them on
at most $\zeta ND$ edges with $|e_{ij}|\ge a_lh$, by removing $w$
and using Lemma~\ref{gain}. The intermediate bands
$(\theta_l h/2,a_l h)$ are disjoint, so their average cost is at
most $LND/m$. Edges outside $I\times J$ cost $o(ND)$ by the upper
degree bound. Every clean edge in the rectangle missed even at the
loosest tolerance costs one full unit relative to the competitor.
Thus at most
\begin{equation}\label{badmass}
           (2\zeta+L/m+o(1))ND
\end{equation}
such clean edges are missed. One fixed threshold would leave an uncontrolled
mass immediately above its boundary.

\paragraph{From observed products to all products.}
On $I\times J$ let $Z'=(UV^\T-XY^\T)/h$, and extend by zeros.
Its entries are bounded by $C_5=2B+B^2$. All but the clean exceptions
in \eqref{badmass} have $|Z'_{ij}|\le2\theta_1$ on $H$.
The matrix $W$ of entrywise squares of $Z'$ has rank at most $(2r)^2$
by expanding products of rank-one terms. Consequently
\[
 \left|\frac{1}{ND}\sum_{ij} F_{ij}W_{ij}
       -\frac p{N^2}\sum_{ij}W_{ij}\right|
 \le \frac{L}{N\sqrt D}\norm{W}_*
 \le \frac{2rLC_5^2}{\sqrt D},
\]
where the nuclear norm is the sum of singular values. This deterministic
bound holds regardless of data selection. For any prescribed $\tau>0$
we may therefore arrange
\begin{equation}\label{prod}
      \norm{U_I V_J^\T-X_I Y_J^\T}_F\le \tau h N
\end{equation}
by making $\zeta,1/m,\theta_1$ small enough, since the squared
normalized bound times $p$ is at most
$4L\theta_1^2+C_5^2(2\zeta+L/m)+o(1)$.

\paragraph{A frame with bounds independent of the round.}
We give the details to control both accumulated errors and the coordinates
of exceptional vertices. Use subscripts $I,J$ for row restrictions.
The $r$-th singular value of $X_IY_J^\T$ is at least $\sigma^2N$.
For $\tau\le \sigma^2/2$, \eqref{prod} implies that both $U_I,V_J$
have least singular value at least $\sigma^2\sqrt N/(2S)$, since
their norms are at most $S\sqrt N$. Write
\[
       U_I=X_I A_0+E_0,\qquad X_I^\T E_0=0
\]
by least squares. Project \eqref{prod} onto the complement of the
column space of $X_I$. This gives
$\norm{E_0}_F\le(2S/\sigma^2)\tau h\sqrt N$. Also
$\norm{A_0}_{\op}\le S/\sigma$. For small $\tau$ the least singular
value of $X_I A_0$ is at least $\sigma^2\sqrt N/(4S)$, so
$\norm{A_0^{-1}}_{\op}\le4S/\sigma^2$.
Projecting instead onto the column space gives
$\norm{A_0 V_J^\T-Y_J^\T}_F\le\tau h\sqrt N/\sigma$. In particular
\begin{equation}\label{frames}
 \norm{U_I-X_I A_0}_F+\norm{V_J-Y_J A_0^{-\T}}_F
       \le C_6\tau h\sqrt N .
\end{equation}
Since $U_I$ is within $(2C_4+1)h$ per row of the old framed truth
$X_I T^\T$, we have $\norm{A_0-T^\T}_{\op}=O(h)$.
The inverse transpose changes by $O(h)$ as well, by the inverse
difference identity and the fixed bounds.

The algorithm computes a whitening matrix $W_0$ with
$W_0^\T(U^\T U/N)W_0=I_r$ by Cholesky factorization, using
\emph{all} rows. If the factorization fails, return zero on that branch.
On the event under study $W_0,W_0^{-1}$ are bounded by constants
depending only on $S,\sigma$ from the bounds on $U_I$ and $U$.
Replace $U,V$ by $UW_0,VW_0^{-\T}$. The new true row frame in
row notation is $A_0W_0$. Indeed, by \eqref{frames} and boundedness
on the $o(N)$ omitted rows,
\[
  \norm{UW_0-X A_0W_0}_F/\sqrt N\le C_7\tau h+o(1).
\]
Here the $o(1)$ need not be $o(h)$. It is used \emph{only} to bound
the frame. Since $UW_0/\sqrt N$ has orthonormal columns, the singular
values of $X A_0W_0/\sqrt N$ lie in $[1/2,2]$ for small $\tau$.
Thus $A_0W_0$ has norm at most $2/\sigma$ and inverse norm at most two.
This returns us to the same bound $R$.

Finally project all output vectors onto the ball of radius $S$.
True framed vectors are inside it. By \eqref{frames} on the retained
sets, the fraction of errors above $h/2$ is at most $C_8\tau^2+o(1)$
on each side. Choose $\tau$ so this is below $b$. For \emph{every}
vertex after initialization, its center had error $O(\eps+q_{\rm old})$
in the old frame. At initialization its center had error at most $h=1$.
Its shift and the change from $T^\T$ to $A_0$ each cost $O(h)$,
before whitening. Both projections are nonexpansive relative to the
applicable in-ball truth (use the old frame at the first projection).
Whitening costs a bounded factor. This proves \eqref{recursion}.

\paragraph{Order of choices.}
Choose the graph and covariance bounds, then $R,S$, the local constants,
$b,B$, and $\tau$. Next choose $\zeta,m,\theta_1$ and the remaining
bands as above, applying Lemma~\ref{gain} with fixed parameters at
each choice. Finally select the mesh and $c_*$, followed by the score
compression accuracy. No constant depends on the number of rounds.
All random events were established for arbitrary assignments at every
needed scale.

\section{Completion of the upper bound}

For $\eps>c_*$ return zero, increasing constants if necessary.
Otherwise run the step at $h=1,1/2,\ldots,h_*$, ending at the
smallest dyadic scale at least $\eps/c_*$. Thus
$h_*<2\eps/c_*$. The output invariant supplies the input assumption
at the next scale. Repeat the step at $h_*$ a further $\ell$ times.
Let $A_*>1+2C_3$ and $K_*=4L^2/c^2$. After $t$ extra steps, for
every $0\le j\le t$, the fraction on each side with error above
$A_*^j h_*$ in that round's frame is at most
\begin{equation}\label{tail}
                  b(K_*/D)^j.
\end{equation}
For $j=0$ this is the invariant. For the induction, by
\eqref{recursion} a violation at level $j\ge1$ requires at least $cD$
neighbors violating level $j-1$ in the old frame. Apply \eqref{expand}.
This uses no stochastic independence of successive errors.

Take $\ell$ minimal with $Nb(K_*/D)^\ell<1$. For large $N$ this is
$O(\log N/\log D+1)$. Then every error is at most $A_*^\ell h_*$.
Moreover the mean squared factor error on either side is at most
\[
 h_*^2\left(1+b A_*^2\sum_{j=0}^{\ell-1}
                        (A_*^2K_*/D)^j\right)=O(\eps^2).
\]
Bounded factors in the final frame give
$|\widehat M_{ij}-M_{ij}|\le S(d_i+d_j)$, where $d_i,d_j$ are
their final row and column errors. This proves \eqref{risk}.
In fact the same tail argument gives $O(\eps)$ error in every fixed
normalized finite moment norm. The number of steps is
$O(1+\log^+(1/\eps)+\log N)$. Each step uses polynomially many
arithmetic operations, comparisons and square roots by the tuple
search, Lemma~\ref{compress}, Corollary~\ref{opt} and Cholesky.
For a total algorithm on every input, return zero for
$D\le2K_*$ or observed degrees outside $[\alpha D,LD]$.
Cap each direction search at $\lfloor32/t^2\rfloor+1$ accepted
directions and return zero if the cap is reached. These guards never
fire on the proved events for sufficiently large $N$. They require
no test of the hidden graph.

\paragraph{A faster randomized implementation.}
At $D=\Theta(\log N)$ the deterministic bound with rounded counts is
$O(N^2\log^2 N)$ per round for fixed parameters and large $N$.
Use adjacency lists with readings attached, accumulating block sums
over the observed edges only. A version with fresh private randomness
takes $N$ times a fixed power
of $\log N$ per round at polynomially small tolerance. Here the order
of quantifiers for the extra randomness matters. On the same good
factor event, \emph{for each} allowed input fixed before the random
bits, the extra failure probability is at most $N^{-2}$.

Indeed, in the power search of Lemma~\ref{compress} replace the $N$
starting vectors by independent random sign vectors. For any fixed
top unit direction $v$ and random sign vector $g$,
$\avg(v^\T g)^2=1$ and $\avg(v^\T g)^4\le3$.
By Cauchy--Schwarz the probability that $|v^\T g|\ge1/2$ is at
least $3/16$. Since $\norm g=\sqrt N$, the same power count reduces
the relative norm of the low singular part to at most
$2\sqrt N\,2^{-m}$ in that event. For $T$ rounds there are at most
$C_9T$ such searches by the caps. Use $O(\log(2NT))$ starts per
search, with the constant chosen so that the conditional failure
probability at each search is at most $1/(C_9TN^2)$.
Fresh draws allow a union bound under adaptive choices.
Using rounded counts, sparse matrix products and the same local fits,
the resulting operation count is
\[
 O\big(TN[D\log N\log(2NT)+D^{r+2}]\big).
\]
This bound is for output in factor form. Neither implementation is
intended to be practical with the proof's mesh constants.

\section{Why the thresholds are necessary}\label{necessary}

Give the decoder all column factors, the entire clean mask, and the
offset law. Use uniform factors and independent uniform offsets in
$[1,2]$ on the observed bad edges. Fix a ball $U$ of radius $\rho$
centered at zero inside the factor ball. For an incident column $y$,
the interval
\[
                \bigcap_{x\in U}(x^\T y+[1,2])
\]
has length at least $1-2\rho$. Call a row hidden if its factor is in
$U$, it has no clean edges, and all its readings lie in the corresponding
common intervals. Given the column factors, these events are independent
across rows in the independent model. In a fixed design they are likewise
independent conditional on the graph and columns. We count events before
disclosing the mask.

For independent sampling one row is hidden with probability at least
\[
       \rho^r\left[1-(D/N)\{p+2\rho(1-p)\}\right]^N .
\]
For $D\le(1-\delta)\log N/p$ and $\rho$ sufficiently small this is at
least $\rho^r N^{-1+\delta/2}$ for large $N$. For a fixed graph with
at most $(1-\delta)N\log N/\lambda$ edges, a positive fraction of the
rows have degree $d_i\le(1-\delta/2)\log N/\lambda$. Each is hidden
with probability at least
\[
       \rho^r[(1-p)(1-2\rho)]^{d_i}\ge\rho^r N^{-1+\delta/4}
\]
after decreasing $\rho$ if needed. Thus in both cases the number of
hidden rows tends to infinity in probability.

Reveal their indices and all remaining row factors. Conditional on
this information and the data, the hidden factors are independent
uniform draws on $U$. Indeed, the likelihood of every such row's
readings is constant there. With high probability the column factor
matrix has least singular value at least $\sigma\sqrt N$. For any fixed
estimated row of entries, two hidden factors compatible with row
Euclidean error $\le t\sqrt N$ must then be within $2t/\sigma$.
For small fixed $t>0$, the conditional chance of this accuracy on each
hidden row is at most $1/2$. The same holds after conditioning on
decoder randomness. Success on all hidden rows has probability $o(1)$.
Either maximum error $\le t$ or normalized Frobenius error
$\le t/\sqrt N$ would imply this success. This proves the converse.

\section{Counterexamples and limitations}\label{boundaries}

\paragraph{A Hadamard example for the quantifiers.}
Take $N=2^k-1$ and remove the first row and column of a normalized
Sylvester Hadamard matrix of order $N+1$, leaving $B$. Then
$BB^\T=(N+1)I-\J$ and the row and column sums are $-1$. Use all
entries and take the two candidate clean masks $(\J\pm B)/2$.
Both satisfy \eqref{degrees}--\eqref{spectral} for $D=N,p=1/2$ and
suitable absolute constants. With symmetric factor laws the two truths
$M$ and $-M$ have identical marginal laws. The readings $B\circ M$
(entrywise multiplication) agree with the two truths on the two masks.
Thus offsets chosen after seeing the factors could preclude recovery.
Similarly, even for fixed offsets there cannot be one common success
event over \emph{all} offset arrays and masks. Such an event for uniform
factors would contain both a typical draw and its row-factor reflection,
with normalized Frobenius separation bounded below, leading to the same
contradiction. This does not contradict a uniform probability bound
for each fixed triple.

\paragraph{A fixed signal is a different problem.}
For two distinct fixed rank-$r$ products $M_1,M_2$ and $p\le1/2$,
given truth $M_i$ let each bad reading independently report the other
product's entry with probability $p/(1-p)$, and zero otherwise.
Each observation has exactly the same law in both experiments, with
weights $p,p,1-2p$ on the two products and zero. For each fixed signal
this is realizable by an additive error law, and the two laws need not
be the same. This rules out uniform recovery over all pairs of a fixed
signal and an unknown error law. Our bounded-density hypothesis provides
independent variation at both ends of every observation.

\paragraph{Randomness on only one side can leave an ambiguity.}
Even reveal a fixed row factor matrix $X$ of full column rank.
For example, cycle its rows through the $r$ coordinate vectors.
Let the independent columns $y_j$ be uniform in the ball of radius
$1/4$ about zero, and fix a vector $b$ of length $1/2$.
Compare the truths with column factors $y_j$ and $y_j+b$.
Both sets of column factors have bounded densities in the unit ball.
With $a_i=x_i^\T b$, the second matrix is $M+a\one^\T$, and the
root mean square separation tends to $\norm b/\sqrt r>0$.

For $0<p\le 1/2$, take independent clean indicators with probability
$p$ and read all entries. In the first experiment let each bad offset
be $a_i$ with probability $p/(1-p)$ and $2a_i$ otherwise.
In the second use $-a_i$ with probability $p/(1-p)$ and $a_i$
otherwise. All the draws are independent of the random factors.
Conditional on the same underlying $Y$, both experiments give the
product law with masses $p,p,1-2p$ at
$M_{ij},M_{ij}+a_i,M_{ij}+2a_i$ respectively.
Couple the readings and the estimator's randomness. A common output
cannot approach both truths. This rules out a uniform guarantee when
the factor densities on the random side are unknown and the other
side can be fixed, even with that fixed side disclosed.

\paragraph{Why a constant maximum-error multiplier is unavailable.}
Consider any fixed observation graph of maximum degree $O(\log N)$,
and take all offsets zero. Choose one row and a column at graph
distance at least $l=\lfloor c'\log N/\log\log N\rfloor$ for small
$c'>0$. Such a column exists by counting walks, allowing infinite
distance. Put $s_v$ equal to distance from the row truncated at $l$.
It is 1-Lipschitz on edges. Replace row factors by
$\exp(t s_i)x_i$ and column factors by $\exp(-t s_j)y_j$.
All measured products change by at most $2t$ for small $t$, yet
the chosen pair changes by at least $c''tl$ with constant probability
under the uniform law, for $tl$ small. The shifted joint law differs
in total variation by $O(Ntl)$ by comparing volumes one ball at a
time. Take $t=o(1/(Nl))$. A uniform success guarantee at tolerance
$2t$ must therefore apply with high probability to the original and
shifted instances together. The shifted readings are admissible for
both, forcing a maximum-error multiplier of order at least $l$.
The argument adapts the shifting technique of Lundelius and Lynch
\cite{lundelius} for clock synchronization, also used in \cite{clock}. We do not know the optimal multiplier for random graphs.

\paragraph{Why absolute loss alone is insufficient.}
Return to the Gaussian scaling with independent Bernoulli clean
indicators of probability $p$. Read all entries and use bad offsets
$1/\sqrt r$ and no perturbation. Replace the first outer product
in the Gaussian signal by $\J/\sqrt r$, giving another matrix of
rank at most $r$. Its root mean squared distance from the truth is
$(\sqrt 2+o(1))/\sqrt r$ in probability. Yet its average absolute
residual multiplied by $\sqrt r$ converges to
\[
 p\,\avg|1-GG'|+(1-p)\,2/\pi
 \le p\sqrt 2+(1-p)\,2/\pi
\]
for independent standard normals $G,G'$. The truth costs $1-p$
in the limit. All averages concentrate, since disjoint edges are
independent, pairs of edges sharing a vertex number $O(N^3)$, and the
summands have bounded second moments.
The competitor therefore wins with high probability when
$p\,(1+\avg|1-GG'|-2/\pi)<1-2/\pi$, in particular for
$p<(1-2/\pi)/(1+\sqrt 2-2/\pi)\simeq0.2044$. It loses for
$p\ge(1-2/\pi)/(2-2/\pi)\simeq0.2665$, since
$\avg|1-GG'|=1+2\avg(GG'-1)_+>1$. This comparison alone says nothing about fixed
points of alternating regression.

\section{Relation to prior work}\label{prior}

The contrast of interest is the source of randomness. In the setting
of principal component pursuit, Ganesh et al.\ \cite[Assumption B]{ganesh}
use random signs to correct a high density of corruptions.
Chen et al.\ \cite[Theorems 1 and 2]{chen} treat errors and erasures
together. Their first guarantee imposes a constant cap on the corruption rate
for general signs. Their second permits a corruption rate approaching
one under independent symmetric signs. In their notation the latter
requires $p_0(1-\tau)^2\gtrsim\mu r\log^6 N/N$, in addition to
conditions on deterministic damage. Those results cover incoherent
matrices and can allow growing rank, and give exact recovery under
their hypotheses.

It is important to include the sign derandomization in this comparison.
Cand\`es et al.\ \cite[Theorem 2.3]{clmw} pass from independent signs
at rate $2q$ to prescribed signs at rate $q$ by removing the errors whose
sign disagrees with an independent random sign.
Chen et al.\ \cite[Lemma 1]{chen} give the sampled version. Combining
this with their Theorem 2 in the purely Bernoulli setting gives
prescribed signs for any fixed corruption rate $q<1/2$ with enough
observations, by applying the random-sign bound at $2q$.
This reasoning stops at one half. The regime of particular interest
here is $p\le1/2$. Independent row and column sign flips preserve rank
but fail to generate independent entry signs. For example, from a
common bias their signs multiply to one around every fully biased
four-cycle.

The oblivious-noise model of d'Orsi et al.\ \cite{dorsi} is also
relevant. Their low-rank estimation analysis uses independent symmetric
noise entries. Here a single fixed gross offset can occur on every
bad observation. The independence we use is between the entire
gross array and the factors. Independent continuous variation of
bounded factors is a substantive restriction. The independence assumption lets the auxiliary dense experiment
keep the latent factors independent of the offset colors.

Two further works treat errors at unknown positions without random
signs. Pimentel-Alarc\'on and Nowak
\cite[Theorem~1]{r2pca} recover a generic low-rank matrix exactly by
searching for small submatrices of the correct rank, with continuously
distributed error values and at most a fraction of order $1/r$ of
corrupted entries in each row, so a clean majority. Ma and Olshevsky
\cite[Theorem~1]{mmsr} treat rank one, positive entries and a random
sampling graph; a row or column is corrupted if any of its readings is,
at most $F$ corrupted rows and columns may neighbor any row or column,
the corruptions are adversarial, and the uncorrupted rows and columns
are recovered. Their sufficient sampling density
$(\log n+2F\log\log n+x)/n$ with $x=o(\log\log n)\to\infty$ is sharp among
skew-nonamplifying algorithms. Neither allows a clean minority or an
error proportional to $\eps$ under adversarial perturbations;
Pimentel-Alarc\'on and Nowak allow any rank, but with a corrupted
fraction at most of order $1/r$ in each row.
We expect, but have not checked, that the submatrix search would
recover a matrix of fixed rank exactly at any $p>0$ when every entry is
read and there is no perturbation; Theorem~\ref{main} adds the sampling
threshold, its lower bound and stability under adversarial
perturbations.

\paragraph{Spectral preprocessing and non-Gaussian component analysis.}
Elementwise preprocessing before a spectral step has been analyzed
for spiked matrices in white noise \cite{feldman}. In
Section~\ref{growing} the phase denominator is estimated separately
in each row, and the projection comes from the clipped raw data.
A single observation participates in both operations.

The linear test in Section~\ref{stein} is an application of the
non-Gaussian component analysis identity \cite{ngca}. Related
approaches use spectral differences \cite{tvngca} or lattice
structure \cite{dk}. In our case each column has a different
deterministic shift. The relevant question is why \emph{some} test
must detect a surplus dimension. The residual phase and the atom of
zero offsets supply this implication collectively across rows.
Statistical query lower bounds for moment-matching alternatives
\cite{dkrs} do not by themselves give a lower bound for this
matrix experiment.

\section{Open questions}\label{questions}
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\item What is the sampling threshold for linear stability when
$r$ grows and the clean mask is Bernoulli? Theorem~\ref{box} uses a
row quota and concerns consistency. Its converse exploits columns
that a typical Bernoulli mask would exclude.
\item Can the restriction $\eps\le r^{-C}$ in Theorem~\ref{stable}
be relaxed with a constant independent of rank in the error bound?
Can one dispense with bounded gross offsets in that theorem?
\item Are the dependence of the rank exponent and the number of
moments on the clean fraction necessary? A reduction would have
to account for the residual information available to the estimator.
\item Can the Gaussian assumption at growing rank be replaced by
a wider family of factor laws, or by independent perturbations of
fixed factors as at fixed rank?
\item Can one learn an unknown finite set of offset values under
conditions that still allow exact assignment by the path statistic?
\item At fixed rank, what is the optimal maximum-error multiplier
on random graphs? Can one reach the critical sampling window or
obtain useful constants in the nearly linear implementation?
\end{enumerate}

\appendix
\section{Sampling in the Gaussian stability argument}\label{sampled}
\noindent\textbf{Unchecked extension for review.}
This appendix records a proposed modification of Theorem~\ref{stable}.
It is excluded from the claims of the main text.
Neither the growing amplitude bound nor the sampling step here has
had a separate proof examination.

\paragraph{Proposed range.}
Keep the clean graph and Gaussian hypotheses of Theorem~\ref{stable}.
Choose the entire offset array and the underlying clean graph
independently of the factors, before sampling. Independently observe
each entry with probability $q$, using a mask $G$. Set
$K=\max(r,B,1/q)$ and suppose
\[
 \log^4 N\le r,\qquad K\le N^{c},\qquad
 \eps\le K^{-C}
\]
for sufficiently small $c>0$ and sufficiently large $C$ depending
on $p$. The proposed conclusion is root mean squared error
$O_p(\eps+\eta)$ for any positive tolerance $\eta$.
The product of any fixed polynomial in $K$ occurring below with
$h=N^{-1/4}+\eps$ can be made smaller than $K^{-100}$ by choosing
the exponents last. All tensor degrees depend only on $p$.

\paragraph{Projection before taking moments.}
Use $t_j=(M+E)_{:j}/\alpha$ for the ideal unobserved columns and
$t'_j=(G\circ Z)_{:j}/(q\alpha)$ for the actual input, with
$\alpha=\sqrt{N/r}$. Conditional on the factors, independent
sampling errors without $w$ have mean zero and entries bounded
by a polynomial in $K$ before division by $\alpha$.
Hoeffding on two fixed-radius sphere nets, followed by a
Frobenius bound on the adaptive perturbations, gives
\[
 N^{-1/2}\norm{[t'_j-t_j]_{j=1}^N}_{\op}
 \le \operatorname{poly}(K)h,\qquad
 \max_j(\norm{t_j}+\norm{t'_j})\le\operatorname{poly}(K).
\]
Consequently the root mean square of $\norm{J(t'_j-t_j)}$ over
columns is at most $\operatorname{poly}(K)h$ simultaneously for
all orthogonal projectors $J$ of polynomial rank in $K$.

Compute $Q$ and $S$ from $t'_j$. The operator distance from $Q$ to
$Q_0=\langle tt^\T\rangle$ is at most $\operatorname{poly}(K)h$.
Since $\tr Q_0=O(rK^2)$, comparison to the eigenvalues of $Q_0$
above $1/4$ gives $\operatorname{rank}S=O(K^3)$. Using the crude
entry bound for the weighted readings gives
$\alpha\norm{Se_i}\le O(K^2)$. As before
$\norm{(I-S)U}_F\le\operatorname{poly}(K)h$.

In the test $D_{i,a,\omega}(W)$ use $S t'_j$ in the linear and tensor
factors, the observed residual $Z_{ij}-\alpha e_i^\T Wt'_j$,
and weights $G_{ij}/q$ in the empirical average.
Keep the derivative term for $u\in S$. Extend the dyadic grid
to $100K^3$. Replacing $St'_j$ by $St_j$ throughout, including in
the correction subtracted from the reading, costs
$\operatorname{poly}(K)h$ by the projected column bound, even
with weights at most $1/q$. Removing $w$ in the observed residual
has the same cost.

To remove $G_{ij}/q$ from these ideal averages, condition on
$X,Y,E$ and first use unprojected tensors $t_j^{\otimes a}$ for
$0\le a\le m$. Apply the symmetrization argument of
Section~\ref{stein} along each row to weights $G_{ij}/q-1$
and phases
\[
 \exp\!\left(\mathrm i\omega[(M+E)_{ij}-l^\T t_j]\right),
                  \qquad \norm l\le 100K^3 .
\]
The tensor norms, frequencies and contraction bounds are polynomial
in $K$. Project onto $S$ in each tensor slot only after this uniform
bound and contract with or insert $u$ as appropriate. This order
allows $S$ and $W$ to depend on sampling. Thus the test operator
differs by at most $\operatorname{poly}(K)h$ from the full ideal
operator restricted to $S$ and projected on its output tensor slots.
The true-space estimate follows as in \eqref{stein-pass}. The test
for surplus dimensions contracts only with $v\in W\subseteq S$,
so projection does not affect the contradiction.

\paragraph{Iteration budget.}
Require $\norm{(I-W)U}_F\le K^{-40}$. In the notation of
Section~\ref{stein}, the mean of $s_i^2$ is at least $1/r$
for an extra-dimensional $W$, and $\max s_i=O(K^2)$.
A fraction $\Omega(K^{-5})$ of rows therefore has
$s_i\ge1/(2\sqrt r)$. The error in the identity reconstructing
$E$ has root mean square at most
$O(K^{-38})+\operatorname{poly}(K)h$, so discarding rows above
$K^{-2}$ costs a negligible fraction of these rows.
Thus $\norm{D(W)W}_{\op}^2\gtrsim K^{-8}$ by the rank bound.
Use cutoff $K^{-12}$ and cap the procedure at $K^5$ updates.
The log determinant of $I+K^{12}A$ gains $\Omega(\log K)$ per
update and remains $O(K^3\log K)$ under the cap. The trace estimate
for the signal still ensures leakage at most $K^{-40}$.
Projecting the weighted zero-filled data onto the terminal space
then gives initial root mean square error at most $K^{-20}$.

\paragraph{Sampled refinement.}
Let $\mathcal T$ be the true tangent space. With high probability,
for every $L\in\mathcal T$,
\[
 c_p q\norm L_F^2\le \norm{G\circ H\circ L}_F^2
       \le\norm{G\circ L}_F^2\le C_p q\norm L_F^2 .
\]
Apply matrix Bernstein to the projected coordinate outer products
with coefficients $G_{ij}-q$ or $(G_{ij}-q)H_{ij}$, conditional on
the factors and $H$. The summand norm is $O(r/N)$ and the variance
bound is $O(qr/N)$, as in Theorem~\ref{modes}. This gives deviation
$o(q)$ since $qN\gg r\log N$. Use the full clean lower bound for
the mean. The observed degrees are $O(qN)$, with at least
$\Omega_p(qN)$ sampled clean entries per row and column.

Take $\eps\le\delta\le K^{-20}$. Normalize the individual absolute
losses by $qN$. Conditional on the masks and offsets the Gaussian
neighborhood estimates hold as before, with $qN$ in place of $N$.
Moving from the full absolute design error to the sampled one costs
at most $1/q$. The column regression then has design cost
$O_p(K^2\delta)$ and coefficient errors $O_p(K^3\delta)$.
The row regression has design cost $O_p(K^4\delta)$ and
coefficient errors $O_p(K^5\delta)$. Thus the aligned factor errors
per row are $O_p(K^5\delta)$, the comparison point has maximum error
$O_p(K^{10}\delta^2)$, and the tangent projector changes by
$O_p(K^5\delta)=o(q)$. Both sampled quadratic bounds persist
on the estimated tangent by the triangle inequality.

Use a box of radius $K^6\delta$ and Huber threshold
$\tau=4K^6\delta$ on the observed entries only. The lower bound
in the comparison is now $c'_p q\norm\Delta_F^2$.
By Cauchy--Schwarz, the upper sampled bound and the total sample
size, the score replacement costs at most
\[
 C_p qN(\eps+K^{10}\delta^2)\norm\Delta_F .
\]
The true tangent projection of $G\circ\operatorname{clip}_\tau(E)$
has norm $O(\tau\sqrt{qNr})$ by the Gaussian argument conditional
on the masks and offsets. Changing the projector costs at most
$O_p(K^5\delta)N\tau$. Dividing by $qN$ yields the proposed bound
\[
 \norm{Q-M}_F/N
 \le C_p\left(\eps+K^{12}\delta^2+
               K^6\delta\sqrt{r/(qN)}\right).
\]
The same halving schedule applies with a small constant times
$qN^2\delta^2$ as the summed Huber objective tolerance.
The uniform sampling comparison for the data-dependent tests
and the powers in this argument require independent checking.

\section*{Role of AI}
AI assisted the derivations, the formalization, the literature search
and the exposition under the author's direction. Process-separated AI reviews checked the
proofs; they are not independent expert peer review, and no independent
human expert has examined the proofs. The release repository records the
sources, the reviews and their dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/matrix-recovery-minority-clean}} on December 28, 2026, at 04:32 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25705304}{doi:10.5281/zenodo.25705304}, was registered the same minute. It contains every result stated here; this copy differs from it only in the title block and this section.\par}

\end{document}